\documentclass[11pt]{amsart}
\usepackage{aranstyle}
\RequirePackage{amssymb,amsmath,mathtools}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\backmattersection}[1]{\section*{#1}}
\newcommand{\nocompetinginterests}{The author declares no competing interests.}
\newcommand{\nofunding}{This research received no specific funding.}

\title[Antipodal pairs and difference-body vertices]{Three-Dimensional Maxima for Antipodal Pairs and Minima for Strictly Antipodal Pairs in Every Dimension}
\author{Aran S. Ziegler}
\address{Auckland University of Technology, Auckland, New Zealand}
\email{pvx6961@autuni.ac.nz}
\date{27 December 2026}
\hypersetup{pdftitle={Three-Dimensional Maxima for Antipodal Pairs and Minima for Strictly Antipodal Pairs in Every Dimension},
 pdfauthor={Aran S. Ziegler},pdfsubject={Antipodal pair counts and vertices of difference bodies},
 pdfkeywords={antipodal pairs, strictly antipodal pairs, difference bodies, convex polytopes, extremal graphs, Lean 4}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vertx}{\operatorname{vert}}
\newcommand{\an}{\operatorname{a}}
\newcommand{\sa}{\operatorname{sa}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cl}[1]{\left\lceil #1\right\rceil}

\newcommand{\Nguyen}{Nguy\leavevmode\rlap{\raisebox{.45ex}{\char126}}\^en}
\begin{document}
\begin{abstract}
Among \(n\) points in real three-space, the maximum number of antipodal pairs is \(\binom n2\) through eight points and \(\lfloor 3n^2/8\rfloor+4\) thereafter. The strict maximum is \(\binom n2\) through five points, \(14\) at six, and \(\lfloor(n^2+n-2)/3\rfloor\) for \(n\geq7\). These formulas answer Gr\"unbaum's three-dimensional questions about antipodal pairs and difference bodies. In every dimension \(d\geq2\), the minimum number of strictly antipodal pairs among the vertices of a \(d\)-polytope with \(d+k\) vertices, \(1\leq k\leq d\), is \(\min\{\binom{d+1}2+k-1,\binom{d+k}2-2k(k-1)\}\). This settles the remaining strict minimum problem of Makai and coauthors (2021) and proves the optimality of their two constructions. The maximum proofs count subgraphs constrained by affine dependences. For the minimum we project along a direction common to two nonadjacent vertices and prove connectivity below \(2d\) vertices. Doubling the strict extrema gives the corresponding vertex counts for difference bodies. The displayed extrema and their attainment are formalised in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}
Let \(X\) be a finite subset of \(\R^d\), and put \(P=\conv X\). An unordered pair of points of \(X\) is \emph{antipodal} if the points lie on two distinct parallel supporting hyperplanes of \(P\), one on each hyperplane. It is \emph{strictly antipodal} if each hyperplane meets \(X\) only at the specified point. Equivalently a linear functional has a maximum at one point and a strictly smaller minimum at the other, with both extrema unique in the strict case. Write \(\an(X)\) and \(\sa(X)\) for the two numbers of pairs.

The two extremal problems for strict pairs have a common interpretation. Write \(\vertx P\) for the vertex set and \(P-P=\{u-v:u,v\in P\}\) for the difference body. By Gr\"unbaum's observation \cite[p.~9]{Grunbaum63}, also used in \cite[pp.~185--186]{MM93}, for \(|X|\geq2\) we have
\begin{equation}\label{eq:difference}
 |\vertx(P-P)|=2\sa(X).
\end{equation}
Indeed a functional uniquely maximises on \(P-P\) at \(x-y\) if it uniquely maximises on \(P\) at \(x\) and uniquely minimises there at \(y\). Conversely a functional exposing a vertex of \(P-P\) must have both extrema unique on \(P\), since fixing either summand and varying the other would otherwise give distinct maximisers. Any representation of that vertex must attain both extrema. Thus the ordered pair representing it is unique, and each strict pair supplies two opposite vertices.

\subsection{Maxima in three dimensions}
Gr\"unbaum \cite[p.~9, Section~3(v)(b) and (vi)]{Grunbaum63} asked for the maximum number of vertices of a difference body with the number of vertices of the original polytope prescribed, and for the maximum number of antipodal pairs in a finite set. In three dimensions his difference-body question starts at six vertices. For \(n\geq4\) let \(s(n,3)\) denote the maximum of \(\sa(\vertx P)\) over three-dimensional polytopes \(P\) with \(n\) vertices, and \(h(n,3)\) the maximum of \(|\vertx(P-P)|\) over the same class. Let \(a(n,3)\) be the maximum of \(\an(X)\) over all \(n\)-point sets.

\begin{theorem}\label{thm:main}
For every \(n\), the ordinary and strict maxima over all \(n\)-point sets in \(\R^3\) are respectively
\begin{align}
 A(n)&=\begin{cases}
 \binom n2& n\leq8,\\
 \fl{3n^2/8}+4& n\geq9,
 \end{cases}\label{eq:a}\\
 S(n)&=\begin{cases}
 \binom n2& n\leq5,\\
 14& n=6,\\
 \fl{(n^2+n-2)/3}& n\geq7.
 \end{cases}\label{eq:s}
\end{align}
For \(n\geq4\) the ordinary maximum is unchanged if \(X\) must span affinely and lie on the boundary of its hull. The strict maximum is unchanged if \(X\) must be the vertex set of a three-dimensional polytope. In particular
\[
 a(n,3)=A(n),\qquad s(n,3)=S(n),\qquad h(n,3)=2S(n).
\]
\end{theorem}

The distinction between boundary points and vertices matters here. A point in the relative interior of a cube edge can belong to many ordinary pairs and to no strict pair. The ordinary construction uses precisely such points once \(n>8\).

The number of pairs can be quadratic in the number of sites even though the ambient dimension is fixed. Four parallel cube edges give the coefficient \(3/8\) for ordinary pairs. For strict pairs three short arcs and a singleton give the coefficient \(1/3\) and a linear correction. The difficulty is proving that arbitrary finite configurations cannot do better.

Theorem~\ref{thm:main} gives the three-dimensional conclusions of Conjectures~I and~II of \cite{MMNST}, and determines the two large-family thresholds asked for in \cite{CKSW}. The original 1963 questions ask for the maxima themselves. The exact formulas identify the exceptional order six in the strict problem, the threshold eight in the ordinary problem, and the least numbers of sites needed for prescribed pair counts.

\subsection{The strict minimum for a prescribed number of vertices}
In every dimension \(d\geq2\) let \(L_d(n)\) be the minimum of \(\sa(\vertx P)\) over \(d\)-dimensional polytopes with \(n\) vertices. Prescribing vertices is essential. For example, taking extra points on an edge changes the number of sites while leaving \(P-P\) unchanged. We write \(n=d+k\) to measure how far the number of vertices exceeds the dimension. Put
\[
 D_d=\binom{d+1}{2},\quad
 U(d,k)=D_d+k-1,\quad V(d,k)=\binom{d+k}{2}-2k(k-1).
\]

\begin{theorem}\label{thm:minimum}
For \(d\geq2\) and \(1\leq k\leq d\),
\[
 L_d(d+k)=F(d,k):=\min\{U(d,k),V(d,k)\}.
\]
Among \(d\)-polytopes \(P\) with \(d+k\) vertices, the minimum of \(|\vertx(P-P)|\) is \(2F(d,k)\).
\end{theorem}

The two values come from different ways of obtaining \(d+k\) vertices. A simplex has \(D_d\) strict pairs. One can add vertices just beyond a facet so that each contributes a single further pair. Alternatively one can start with a \(k\)-dimensional cross-polytope, with only \(k\) strict pairs, and take \(d-k\) successive pyramids. Each apex is then paired with every previous vertex. Expanding the second count gives
\begin{equation}\label{eq:switch}
 V(d,k)=D_d+(k-1)(d-3k/2).
\end{equation}
For \(k>1\), the first construction minimises when \(3k\leq 2d-2\), the second when \(3k\geq 2d-2\), and both do so at equality. At \(k=1\) both give a simplex.

At six vertices in dimension three the two theorems give \(3\) and \(14\) as the least and greatest strict counts. Thus a three-dimensional polytope with six vertices can have as few as \(6\) or as many as \(28\) difference-body vertices. The same support condition governs both extremes.

\subsection{Earlier results}
Makai and Martini announced the strict vertex-set estimate \(n^2/3+o(n^2)\) in the 1989 Oberwolfach report \cite[p.~9]{MM89}. For the results of their 1991 paper \cite{MM91} we follow the account in Makai, Martini, \Nguyen{}, Soltan and Talata \cite[pp.~5--6]{MMNST}. That account credits \cite[Theorem~2]{MM91} with the strict lower bound \(\fl{n^2/3}\), the ordinary lower bound \(\fl{3n^2/8}+4\) for \(n\geq8\), and an ordinary upper bound \(7n^2/16\) in boundary position. The three arcs and singleton of Csik\'os, Kiss, Swanepoel and de Wet \cite[Theorem~3]{CKSW} give the strict lower bound \(\fl{(n^2+n-2)/3}\), disproving the proposed \(n^2/3+O(1)\) estimate. Our upper bounds show that the cube construction is sharp from eight points and the three-arc construction from seven. At six points that lower bound is \(13\), one short.

In the notation of \cite{MMNST}, \(A_3(n)\) requires affine spanning, \(C_3(n)\) additionally requires boundary position, and \(C^s_3(n)\) requires vertex position. Formula \eqref{eq:s} implies Conjecture~I of \cite[p.~6]{MMNST} for both stated classes. Formula \eqref{eq:a} and the balanced cube construction below give the three-dimensional case of Conjecture~II for both stated classes. The result for segments cited just after that conjecture concerns the corresponding family problem. The finite-set estimate of \cite[Theorem~1.1]{MMNST} has leading term \(2n^2/5\) in boundary position.

In three dimensions the ordinary minimum in boundary position is \(n+2\) by \cite[Theorem~1.2]{MMNST}. In vertex position the strict minimum is six at \(n=4,5,7,9\) and \(\cl{n/2}\) otherwise. The account in \cite[p.~8, (9)]{MMNST} credits \Nguyen{} and refers to the published proof in \cite[Section~3]{MM93}.

The general minimum problem considered here is the one posed by Makai and coauthors \cite[p.~9]{MMNST} for \(d+2\leq n\leq 2d-2\). They denote \(L_d(n)\) by \(\underline{sa}^s_d(n)\). Their Theorem~2.3 and its proof on pp.~21--22 give the two constructions above and compare their counts. Their Theorems~2.15 and~2.18 give lower bounds, including the exact value \(3(d-1)\) at \(2d-1\) vertices. Some smaller cases were also known, for instance \(L_4(6)=11\) by their Theorem~2.9. Theorem~\ref{thm:minimum} proves the matching lower bound throughout the range in their problem. Its proof also recovers the values at \(d+1\), \(2d-1\) and \(2d\) vertices independently.

The remaining values follow from earlier results. In dimension two, \(L_2(n)=\cl{n/2}\) for every \(n\geq4\), including \(L_2(5)=3\) \cite[p.~8, (8)]{MMNST}. Indeed a convex \(n\)-gon with \(j\) pairs of parallel sides has \(n-j\) strict pairs \cite[Theorem~1]{NS94}. An even regular polygon, or the polygon obtained by cutting off one of its corners, attains the bound. For \(d\geq3\) and \(n\geq2d\), the known values are
\[
 L_d(n)=
 \begin{cases}
 n/2 & n\text{ even},\\
 2d & n\text{ odd},\quad 2d+1\leq n\leq4d-1,\\
 \cl{n/2} & n\text{ odd},\quad n>4d-1 .
 \end{cases}
\]
See \cite[p.~7, (5), and Theorem~2.4]{MMNST} and the construction for large odd orders in \cite[p.~188]{MM93}. The two odd formulas agree at \(4d-1\). Together with Theorem~\ref{thm:minimum} these results determine \(L_d(n)\) for every \(d\geq2\) and \(n\geq d+1\).

\subsection{Organisation}
For the maxima, the constructions in Section~\ref{sec:construction} give the lower bounds directly. The challenge is to prove the upper bounds for an arbitrary set. Both proofs start with the affine-dependence inequality in Section~\ref{sec:rows}. The coefficients of a dependence restrict which pairs can be exposed on opposite supporting planes. For strict pairs this restricts five-cliques and the possible links of four-cycles (Sections~\ref{sec:seven} and~\ref{sec:arrows}). Section~\ref{sec:strictcount} uses those local exclusions to find a low-degree vertex, so that deleting one site permits induction on the number of sites. For ordinary pairs the same coefficient inequality forces either a pair of parallel supporting planes or a parallelogram in a dense five-clique. A smallest counterexample has high minimum degree, so we first exclude nonvertices (Sections~\ref{sec:plane} and~\ref{sec:exposed}), then compare upper and lower counts of five-cliques (Section~\ref{sec:five}), and finally rule out the enclosing square prism (Section~\ref{sec:prism}). Thus the strict proof is a deletion argument and the ordinary proof is a minimal-counterexample argument. Both use local geometry to obtain exact global counts.

For the minimum we must instead force edges. Section~\ref{sec:minexamples} verifies the two constructions. Section~\ref{sec:mingeometry} shows how a connected component constrains the remaining vertices, and how to project at two vertices that fail to form a strict pair. Section~\ref{sec:minbound} uses the projection to control sums of degrees. When those sums can be large, a stronger induction forces a clique, and connectivity accounts for every remaining vertex. Section~\ref{sec:lean} describes the two Lean formalisations and their precise domains.

\section{Constructions and consequences}\label{sec:construction}
\subsection{Four parallel edges}
Through eight points, take a subset of the vertices of the unit cube, including an affine basis when \(n\geq4\). For \(n\geq8\) use the construction in \cite[p.~6]{MMNST}. Distribute the points as evenly as possible among four parallel edges, including both endpoints of each. Two points on different edges differ by one in a horizontal coordinate, and the endpoints on each edge are antipodal as well. With \(n_i\) points on edge \(i\) the resulting lower bound is
\[
 \sum_{i<j}n_i n_j+4=\fl{3n^2/8}+4.
\]
The equality follows by writing \(n=4k+r\), \(0\leq r<4\), with \(r\) classes of size \(k+1\).

For instance, at \(n=9\) the four edge sizes are \(3,2,2,2\). There are \(30\) pairs between distinct edges, and the four pairs of vertical endpoints give \(34\) in total; the middle point of the three-point edge is not a vertex. This illustrates precisely why the statement for ordinary pairs allows boundary points rather than only vertices.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(238,140)
\thinlines
\put(22,15){\line(1,0){110}}
\put(22,85){\line(1,0){110}}
\put(22,15){\line(2,1){72}}
\put(22,85){\line(2,1){72}}
\put(132,15){\line(2,1){72}}
\put(132,85){\line(2,1){72}}
\put(94,51){\line(1,0){110}}
\put(94,121){\line(1,0){110}}
\thicklines
\put(22,15){\line(0,1){70}}
\put(132,15){\line(0,1){70}}
\put(94,51){\line(0,1){70}}
\put(204,51){\line(0,1){70}}
\multiput(22,15)(0,35){3}{\circle*{4}}
\multiput(132,15)(0,70){2}{\circle*{4}}
\multiput(94,51)(0,70){2}{\circle*{4}}
\multiput(204,51)(0,70){2}{\circle*{4}}
\put(12,2){\makebox(20,8){$n_1=3$}}
\put(120,2){\makebox(26,8){$n_2=2$}}
\put(72,128){\makebox(50,8){$n_3=2$}}
\put(188,128){\makebox(48,8){$n_4=2$}}
\end{picture}

\caption{Four parallel edges of a cube, illustrated at nine sites. Any two sites on distinct vertical edges are ordinarily antipodal; on each edge only the two endpoints form an ordinary pair.}
\label{fig:cube}
\end{figure}

\subsection{Three arcs and a point}
We give explicit coordinates for a construction of the type in \cite[Theorem~3]{CKSW}. Write
\[
 R(x,y,z)=(-y,-z,x),\quad A_t=(1-t^2,1-t^2,t),\quad
 B_t=RA_t,\quad C_t=R^2A_t
\]
with all parameters in \([0,1/100]\), and take \(D=\tfrac9{10}(1,-1,1)\). Here \(R^3=1\) and \(RD=D\). Put \(Q_t(u)=1+t^2-(u-t)^2\).

The reason for the quadratic parametrisation is that a tangent linear functional on a parabola has a single extremum at the chosen parameter. The cyclic map lets one select an arbitrary point on one arc and an arbitrary point on another, and makes these two points the unique extremes on the entire construction. The singleton is then handled with a separate witness, not by assuming that it behaves like a fourth arc. The functional with coefficient vector
\[
 (1+4st,2s(1-2t),2t(1+2s))
\]
takes on \(A_u,B_u,C_u,D\), respectively, the values
\begin{align*}
 &(1+2s)Q_t(u),\quad -(1-2t)Q_s(u),\\
 &(1+4st)u-2(t+s)(1-u^2),\quad \tfrac9{10}(1+12st-2s+2t).
\end{align*}
The last two lie strictly between \(-0.1\) and \(0.95\), so its extrema are unique at \(A_t,B_s\). The vector \((-1,4,6t)\) gives values
\[
 3Q_t(u),\quad (1+6t)(1-u^2)-4u,\quad
 -(4+6t)(1-u^2)-u,\quad -\tfrac92+\tfrac{27}5t.
\]
The first is uniquely maximised at \(u=t\), the middle two are between \(-4.1\) and \(1.1\), and the last is below \(-4.4\). Cyclic symmetry gives every required cross pair. For \(n\geq7\) include \(D\) and distribute \(n-1\) points as evenly as possible among the arcs, taking parameter zero on each. The three initial points have \(x-y+z=0\) and are noncollinear, while \(D\) lies off this plane. Every site is exposed. We obtain
\[
 n-1+\fl{(n-1)^2/3}=\fl{(n^2+n-2)/3}.
\]

If the three class sizes are \(r_1,r_2,r_3\), the first term counts the pairs incident with \(D\), while the second is the balanced sum \(r_1r_2+r_1r_3+r_2r_3\). The witnesses above prove strictness against all sites, not merely in the two arcs containing the chosen pair. Figure~\ref{fig:arcs} records the relevant class incidence, without representing intersite distances.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(246,94)
\qbezier(28,71)(53,89)(78,71)
\qbezier(168,71)(193,89)(218,71)
\qbezier(98,9)(123,-1)(148,9)
\put(28,71){\circle*{3}}\put(53,80){\circle*{3}}\put(78,71){\circle*{3}}
\put(168,71){\circle*{3}}\put(193,80){\circle*{3}}\put(218,71){\circle*{3}}
\put(98,9){\circle*{3}}\put(123,4){\circle*{3}}\put(148,9){\circle*{3}}
\put(105,48){\makebox(36,15){$D$}}
\put(123,45){\circle*{4}}
\put(25,86){\makebox(55,8){$A$-arc}}
\put(164,86){\makebox(58,8){$B$-arc}}
\put(100,18){\makebox(48,8){$C$-arc}}
\thinlines
\put(83,71){\line(1,0){80}}
\put(78,61){\line(1,-1){35}}
\put(168,61){\line(-1,-1){35}}
\put(113,48){\line(-2,1){27}}
\put(133,48){\line(2,1){27}}
\put(123,41){\line(0,-1){15}}
\end{picture}
\caption{Schematic of the three arcs and singleton. Lines between classes indicate that every cross pair admits a strict supporting witness. The drawing represents incidence, not a metric projection of the short arcs.}
\label{fig:arcs}
\end{figure}

\subsection{The exception at six}\label{sec:six}
For \(0\leq i\leq5\) take in order
\[
 (-1,6,2),\ (0,0,4),\ (0,5,-2),\ (8,1,0),\ (-3,0,0),\ (-7,2,1).
\]
The first four span affinely. In the following table each vector has its unique maximum at the first index and its unique minimum at the second, as direct scalar products verify.
\[
\begin{array}{c@{\quad}r|c@{\quad}r}
 01&(-8,88,-9)&02&(-4,44,119)\\
 03&(-26,53,75)&04&(28,44,69)\\
 05&(13,25,-2)&12&(3,-3,38)\\
 13&(-26,15,96)&14&(33,33,98)\\
 15&(3,1,7)&23&(-32,57,-36)\\
 24&(19,50,-11)&25&(33,59,-18)\\
 34&(32,29,71)&35&(11,8,-14)
\end{array}
\]
This gives fourteen pairs.

For example, the witness for the pair \(01\) has values \(518,-36,458,24,24,223\), respectively, on the six sites; the maximum and minimum occur uniquely at the specified pair. The first five and all their subsets have every pair strict. The upper bound at six is the strict-clique assertion of Gr\"unbaum \cite{Grunbaum63}. We give a proof below.

\subsection{Inverse questions}
We minimise the number of sites required to attain or exceed a prescribed count. This does not require every intermediate count to be realisable at a fixed order.
\begin{corollary}\label{cor:inverse}
For a positive integer \(q\), the least sizes of unrestricted point sets admitting at least \(q\) ordinary and strict pairs are respectively
\begin{align*}
 N_a(q)&=\begin{cases}
 \cl{(1+\sqrt{1+8q})/2}&q\leq28,\\
 \cl{\sqrt{8(q-4)/3}}&q>28,
 \end{cases}\\
 N_s(q)&=\begin{cases}
 \cl{(1+\sqrt{1+8q})/2}&q\leq10,\\
 6&11\leq q\leq14,\\
 \cl{(\sqrt{12q+9}-1)/2}&q>14 .
 \end{cases}
\end{align*}
For the spanning boundary and strict vertex problems take the maximum of the corresponding answer and four. For at least \(q\) vertices of a difference body the least number of vertices of a three-dimensional polytope is \(\max\{4,N_s(\cl{q/2})\}\).
\end{corollary}
\begin{proof}
Solve the inequalities in Theorem~\ref{thm:main} on their respective ranges, using \(\fl{t}\geq q\) exactly when \(t\geq q\), and apply \eqref{eq:difference}.
\end{proof}

\subsection{Antipodal families}
In the sense of \cite[Definitions~1--3]{CKSW}, require all cross pairs between distinct classes to be antipodal, or all to be strictly antipodal, in the union. Write \(k(3), k'(3)\) for the largest numbers of classes admitting arbitrarily large common finite size in the two cases. Theorem~\ref{thm:main} gives the conjectured values \(k(3)=4\) and \(k'(3)=3\) discussed in \cite[Section~1]{CKSW}. Indeed five ordinary classes of size \(t\) give \(10t^2>A(5t)\) for \(t\geq3\). Four strict classes give \(6t^2>S(4t)\) for \(t\geq2\), since \(18t^2-(16t^2+4t-2)=2(t-1)^2\). Larger classes may be thinned. Four parallel edges and the three arcs give the matching examples. Thus the family assertions follow directly from the finite counts and the old constructions.

\section{Five sites and an outside point}\label{sec:rows}
Use two graphs on the same point set \(X\), with edges the ordinary or the strict antipodal pairs. We say that two sites see each other when they are adjacent, and that each site misses itself. A witness is an affine functional with the indicated extrema. Restricting the point set preserves every edge that survives the restriction, though it may introduce further edges. In particular every exclusion proved for a small set applies to a configuration in a larger one. All subgraphs mentioned below allow additional edges.

\subsection{A coefficient bound}
On distinct points \(P_i\) consider a nonzero affine dependence
\[
 \sum_i p_i P_i=0,\qquad \sum_i p_i=0,\qquad
 H(p)=\sum_{p_i>0}p_i=\tfrac12\sum_i|p_i|.
\]
An ordinary edge \(ij\) implies
\begin{equation}\label{eq:spread}
 p_i-p_j\leq H(p).
\end{equation}
Indeed normalise a witness to take values \(1,-1\) at \(i,j\), and bound the absolute contribution of the other terms by \(\sum_{k\ne i,j}|p_k|\). For a strict edge the inequality is strict, since some other coefficient is nonzero. Also, if all sites are exposed points then at least two coefficients are positive and at least two are negative. Otherwise some site lies in the convex hull of the others. Thus for exposed points \eqref{eq:spread} is strict whenever \(p_i p_j\geq0\), even without an edge.

Suppose now that there are five sites and all comparisons hold. The largest positive coefficient plus the largest absolute negative coefficient is at most \(H(p)\). If there is a zero, the two signs must each occur twice and the four absolute values must coincide. Indeed with \(r\) positive and \(s\) negative coefficients the two largest magnitudes sum to at least \((1/r+1/s)H(p)\). This proves the assertion, and also rules out either sign occurring just once. In the strict case, changing the overall sign if necessary, there are three negative coefficients and two positive ones. Each positive coefficient exceeds the magnitude of each negative one, by comparing the other positive coefficient with that negative one. Call the three negative sites the \emph{base} and the two positive sites the \emph{apices} of this dependence.

\begin{lemma}\label{lem:ratio}
Suppose a dependence \(p\) on five sites satisfies all comparisons strictly, with two positive entries. Let \(Z\) be a further point with affine coordinates \(q_i\) in these sites. Order the sites by nondecreasing \(q_i/p_i\), breaking ties arbitrarily.
\begin{enumerate}
\item If the five form a strict clique, then \(p_1<0\) and \(ZP_1\) is not a strict edge. The same holds if one pair is left unspecified, provided its two coefficients have the same sign and all six points are exposed.
\item If the five form an ordinary clique, then \(Z\) cannot be ordinarily adjacent to all three base sites.
\end{enumerate}
\end{lemma}

\begin{proof}
Put \(M_{ij}=p_iq_j-p_jq_i\), so that for \(i<j\) its sign agrees weakly with that of \(p_i p_j\). On omitting \(P_i\) we have a new dependence, with coefficients \(-p_i\) at \(Z\) and \(M_{ij}\) at \(P_j\), \(j\ne i\). Use the row omitting \(P_1\) only for comparisons between old sites. In the strict case any unspecified pair still present has coefficients with nonnegative product, so the comparisons remain strict. If \(p_1<0\), suppose \(ZP_1\) is an edge of the required type. Use the row omitting \(P_3\) only to compare \(Z\) and \(P_1\).

If \(p_1>0\), only the other positive index can have positive coefficient in the first row. Comparing it with the three old negative indices is impossible for strict comparisons and forces all three of their minors to vanish for weak comparisons. In particular the first three ratios agree in the latter case. If \(p_1<0\) and \(p_2,p_3>0\), the third row has its only possible positive coefficient at \(P_1\), whereas the coefficient at \(Z\) is negative. Even a weak comparison fails. If \(p_1,p_2,p_3<0\), the only positive coefficient of the third row is at \(Z\). Comparison with \(P_1\) is impossible in the strict case and forces \(M_{13}=0\) in the weak case.

In the remaining cases \(p_1<0\). Let \(k\) be the negative index in \(\{2,3\}\), \(l\) the positive index in \(\{4,5\}\), and \(j\) the other index in \(\{4,5\}\). Set
\[
 e_0=p_k+p_l>0,\qquad e_i=-p_i+M_{ik}+M_{il}\quad(i=1,3).
\]
The first row has positive mass \(-p_1+M_{1k}+M_{1j}\). Comparing \(P_j\) with \(P_l\) gives \(e_1\geq0\). If \(p_3<0\), the negative mass of the third row is \(-M_{31}-M_{3l}\). Comparing \(Z\) with \(P_1\) gives \(e_3\leq0\). If \(p_3>0\), its positive mass is \(M_{31}+M_{32}+M_{3l}\). Comparing \(P_1\) with \(Z\) gives \(e_3\geq0\). These three deductions are strict for strict comparisons. But
\[
 p_1e_3-p_3e_1+M_{13}e_0=0
\]
by expansion, and the three terms all have the weak sign of \(-p_3\). This is impossible in the strict case, and forces \(M_{13}=0\) otherwise.

It remains to handle the ordinary case in which the first three ratios agree, under the assumption that \(Z\) sees every base site. Subtract their common value times \(p\) from \(q\). The resulting affine coordinates represent \(Z\) using only \(P_4,P_5\). A witness separating \(P_4\) from \(P_5\) shows that both weights lie in \([0,1]\), and distinctness of the sites makes both weights strictly positive. Neither endpoint can be a base site: if, say, \(P_4\) were a base site, a witness maximising at \(Z\) and minimising at \(P_4\) would, by the strict positivity of the two weights, have to maximise at \(P_4\) as well. Thus \(P_4,P_5\) are the two apices. Now a witness maximising at \(Z\) and minimising at any base site must maximise at both apices. The original dependence, with positive weights on both sides, then forces every base site to maximise too, a contradiction.

\end{proof}

In a strict five-clique every four sites are affinely independent, since a dependence on four would extend by a zero and violate the coefficient bound. Thus the outside coordinates in Lemma~\ref{lem:ratio} always exist in this case. We have recovered that there is no strict six-clique. When just one edge is unspecified one may likewise use the four-clique obtained by dropping one endpoint. Indeed a strict four-clique cannot have an affine dependence by the same estimate with \(r+s\leq4\).

\begin{corollary}\label{cor:slab}
Consider the ordinary graph restricted to \(T\subseteq X\), and let each site miss at most \(d\) sites of \(T\), counting itself. If \(|T|>3d+2\), every five-clique in \(T\) contains a parallelogram or has three and two sites on two distinct parallel planes supporting \(\conv X\).
\end{corollary}
\begin{proof}
A dependence with a zero gives a parallelogram, which is nondegenerate since a clique cannot contain three collinear sites. Otherwise the five span and all coefficients are nonzero. If a comparison is tight, the normalised witness used in \eqref{eq:spread} takes only the two extreme values on the clique. A level containing only one site would force its coefficient to vanish. If all comparisons are strict, the three sets of missed sites of the base together with the two apices cover \(T\) by Lemma~\ref{lem:ratio}, which contradicts the size condition.
\end{proof}

\section{Seven points in the strict graph}\label{sec:seven}
We work throughout the next three sections with strict edges. If \(H\) is a subgraph, its \emph{link} is the graph induced by the sites adjacent to every vertex of \(H\). We shall prove that the link of a four-cycle contains none of \(K_3,C_4,P_5\), where \(P_5\) has five vertices. This is equivalent to a forest with each component of diameter at most three. We begin with a sign restriction that is stronger than the triangle exclusion.

\subsection{Replacing a base site}
Write a five-site relation as
\begin{equation}\label{eq:cell}
 uX+vY+wT=pP+qQ,\qquad u+v+w=p+q.
\end{equation}
We assume all coefficients displayed here are positive and each of \(p,q\) exceeds each of \(u,v,w\). In particular \(p,q<u+v\). For a functional use \(x,y,t,a,b\) for the values on \(X,Y,T,P,Q\). At any strict minimum on \(X\) one has
\begin{equation}\label{eq:small}
 a+b<y+t.
\end{equation}
Indeed, translate the minimum to zero and use \(\min(p,q)>\max(v,w)\) in \eqref{eq:cell}.

Suppose the five are a strict clique with base \(X,Y,T\). The sites adjacent to \(Y,T\), excluding \(P,Q\), form an independent set. To see this let \(R\ne X\) be any such site. The least ratio in Lemma~\ref{lem:ratio} occurs at \(X\). In the row omitting \(X\), the coefficients on \(R,Y,T\) are respectively positive, nonnegative and nonnegative, and those on \(P,Q\) are nonpositive. Comparing each of \(Y,T\) with each of \(P,Q\) in \eqref{eq:spread} shows that each absolute coefficient at \(P,Q\) exceeds both coefficients at \(Y,T\).

Write the new coefficients as
\[
 r,\ y_0,\ t_0,\ -p_0,\ -q_0,
\]
where \(r>0\) and the other displayed magnitudes are nonnegative. Their positive mass is \(p_0+q_0\). The strict comparison between \(Y\) and \(P\) gives \(y_0+p_0<p_0+q_0\), or \(y_0<q_0\). The other three comparisons give
\[
\max(y_0,t_0)<\min(p_0,q_0).
\]
Translating a strict minimum on \(R\) to zero, the affine dependence then yields
\[
 \min(p_0,q_0)(a+b)\leq y_0y+t_0t<\min(p_0,q_0)(y+t).
\]
Thus \eqref{eq:small} holds for a strict minimum at \(R\) too. Two such sites cannot be adjacent, since a witness and its negative would give contradictory inequalities.

\begin{lemma}\label{lem:seven}
On seven distinct sites \(X,R,Y,Z,T,P,Q\) suppose every edge is present with the possible exceptions \(XR,YZ,PQ\). In every nonzero affine dependence on \(X,Y,T,P,Q\) the coefficients at \(P,Q\) have strictly opposite signs.
\end{lemma}
\begin{proof}
Suppose their product is nonnegative. All sites are exposed, so all comparisons on the five are strict. Lemma~\ref{lem:ratio} applied to \(R\) and \(Z\) puts \(X,Y\) in the base. As \(P,Q\) have the same sign they must be the apices. We obtain \eqref{eq:cell}.

Replacing \(X\) by \(R\) gives a relation of exactly the same type, with \(P,Q\) still the apices. Indeed the row omitting \(X\) has the weak signs just described, in particular like signs on \(P,Q\). Its comparisons are again strict, so no coefficient vanishes. Normalise to keep \(v\) fixed and denote the new coefficients by primes. Order \(X,R\) so that \(u'\geq u\), and put
\[
 U=u'-u,\qquad A=p'-p,\qquad B=q'-q.
\]
Subtraction, writing \(r\) for the value on \(R\), gives
\begin{equation}\label{eq:change}
 A(a-t)+B(b-t)=u'(r-t)-u(x-t).
\end{equation}
We claim \(A,B>U\). At a strict minimum on \(R\), equation \eqref{eq:change} gives
\[
 A(a-t)+B(b-t)+U(t-r)=u(r-x)<0.
\]
Choose a witness with \(R\) least and \(T\) greatest. Then \(a-t,b-t<0\) and \(U(t-r)\geq0\), so at least one of \(A,B\) is positive. Next choose a witness with \(R\) least and \(Q\) greatest. Equation \eqref{eq:small} for the replacement relation gives \(a+b<y+t\), and \(y<b\), hence \(r<a<t<b\). If \(B\geq0\), then
\[
 A(t-a)>B(b-t)+U(t-r)\geq U(t-r).
\]
Since \(0<t-a<t-r\) and \(U\geq0\), this implies \(A>U\). Interchanging \(P,Q\) shows that \(A\geq0\) implies \(B>U\). Together with the first conclusion this proves the claim.

Do the same for \(Y,Z\), holding \(u\) fixed, and interchange them if required. The first identity \eqref{eq:change}, including its bounds and its coefficient \(u\), is preserved since it involves neither of these sites.

Although the other coefficients of \eqref{eq:cell} may change in the second replacement, \eqref{eq:change} is itself an identity among the values at \(X,R,T,P,Q\). Retaining \(u\) therefore keeps that identity and the inequalities \(A,B>U\geq0\) available for the new base relation. We now have \eqref{eq:cell} and two change identities, each with the indicated bounds.

We next prove
\begin{equation}\label{eq:slope}
 (p-v)(B-U)<A(q-u).
\end{equation}
Take \(P\) strictly greatest and \(X\) strictly least. Then \(b<t\) by \eqref{eq:small}. Equations \eqref{eq:cell} and \eqref{eq:change}, using \(y<a\) and \(r>x\), give
\begin{align*}
 (p-v)(a-t)+u(b-x)&<(q-u)(t-b),\\
 (B-U)(t-b)&<A(a-t)+U(b-x).
\end{align*}
The first inequality follows by rewriting \eqref{eq:cell} as \(p(a-t)+q(b-t)=u(x-t)+v(y-t)\) and using \(y<a\). The second follows from \eqref{eq:change}, since \(r>x\) and \(u'=u+U\) give \(A(a-t)+B(b-t)>U(x-t)\). Multiply the second inequality by \(p-v\) and the first by \(A\), and add to cancel the term \(A(p-v)(a-t)\). The remaining term \(((p-v)U-Au)(b-x)\) is negative, because \(b>x\), \(0<p-v<u\) and \(A>U\geq0\). As \(t>b\), division by \(t-b\) proves \eqref{eq:slope}.

At any strict minimum on \(R\) with \(a\geq b\), equation \eqref{eq:change} gives
\[
 A(a-t)<(B-U)(t-b)
\]
since \(x,b>r\). Consequently \(t>b\), and \eqref{eq:slope} gives
\begin{equation}\label{eq:barrier}
 (p-v)(a-t)<(q-u)(t-b).
\end{equation}
Finally take \(R\) least and \(Z\) greatest, interchanging \(P,Q\) to ensure \(a\geq b\). Apply \eqref{eq:barrier} also to the negative functional, exchanging the two base pairs and exchanging the two apices. It gives \((q-u)(t-b)<(p-v)(a-t)\), as required for a contradiction.
\end{proof}

\begin{corollary}\label{cor:triangle}
The link of a four-cycle contains no triangle.
\end{corollary}
\begin{proof}
Take \(X,R\) and \(Y,Z\) opposite on the cycle, and the other three sites in its link. In the five-clique obtained by adjoining \(X,Y\) to the triangle, two of the three triangle coefficients have the same sign. Call those sites \(P,Q\) and apply Lemma~\ref{lem:seven}.
\end{proof}

\section{Four pairs and the links of four-cycles}\label{sec:arrows}
Consider four disjoint pairs of sites. Designate a representative in each, denoting the representatives by \(I,J,K,L\) and their partners by \(I',J',K',L'\). Require all edges between pairs, with at most one exception. The exception may only be between the partners of two marked pairs. There is no requirement on the four within-pair edges. We use this setup both with no marked pairs and with two marked pairs.

The representative of a pair is just a choice of one of its two sites. The order of its members, called early and late below, is instead determined by the affine relation with the other three representatives. The proof uses arrows between pairs to encode a negative coefficient. The point of this encoding is that a fully joined four-pair configuration would force four arrows, and the local restrictions on their targets force a directed cycle. Figure~\ref{fig:pair-cycle} distinguishes the arrows on pairs from the actual adjacencies of their members.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(252,88)
\put(0,58){\framebox(76,24){$I:\ I_e,I_l$}}
\put(176,58){\framebox(76,24){$J:\ J_e,J_l$}}
\put(176,6){\framebox(76,24){$K:\ K_e,K_l$}}
\put(0,6){\framebox(76,24){$L:\ L_e,L_l$}}
\put(76,70){\vector(1,0){100}}
\put(214,58){\vector(0,-1){28}}
\put(176,18){\vector(-1,0){100}}
\put(38,30){\vector(0,1){28}}
\end{picture}
\caption{The directed cycle of four pairs. An arrow records a negative coefficient in an affine relation, not an antipodal edge. The contradiction in Lemma~\ref{lem:cycle} assumes each early member sees the next late member.}
\label{fig:pair-cycle}
\end{figure}

\subsection{Orienting each pair}
Take both members of one pair and the representatives of the others. In a dependence the two members have opposite signs by Lemma~\ref{lem:seven}. Indeed one can double two of the other representatives to apply that lemma, leaving one marked pair single if necessary. The four representatives are therefore affinely independent, since otherwise one could extend by a zero. Order the two members as \(I_e,I_l\), called early and late, so that in expressing the late member by the early one and the three other representatives the coefficient of \(I_e\) is positive and at most one. This is possible by the opposite signs. The representative \(I\) may be either member.

At least one of the other three coefficients is negative since \(I_l\) is exposed. Two of the three cannot be nonpositive, since taking \(I_l\) at one and the remaining representative at zero with a strict witness would give a value strictly below one. Name the negative site \(J\). We have
\begin{equation}\label{eq:arrow}
 I_l=(1-u)I_e-MJ+bK+cL,\qquad M=b+c-u,\qquad 0<u<b,c<1.
\end{equation}
Indeed the positive mass is \(1+M\). Comparing \(J\) with \(I_e,K,L\) shows \(u>0\) and \(b,c<1\), and comparing \(I_l\) with \(K,L\) gives \(b,c<M\). Draw an arrow \(I\to J\). In particular the early member is uniquely determined. The equation for a pair is independent of which of its own two sites was chosen as representative.

We will also use this observation after changing one of the other representatives. Provided that the two coefficients within the pair remain opposite and both members see all three other representatives, the derivation of \eqref{eq:arrow} still works. In an equation expressing the old late member with positive coefficient on the old early member, if just one of the three other coefficients is positive and the other two are nonpositive, reversing the two members gives the arrow to that single positive site. This follows from uniqueness and the strict sign pattern in \eqref{eq:arrow}.

\begin{lemma}\label{lem:steer}
Two arrows cannot be reciprocal if their early members are adjacent. They cannot have the same target if their late members are adjacent.
\end{lemma}
\begin{proof}
As a convention in equations involving a witness, use the name of the site for its value. For arrows \(I\to J\) and \(J\to I\), set \(I_e=0,J_e=1\) by a strict witness. From \eqref{eq:arrow} and \(M>\max(b,c)\), \(1>\max(b,c)\), we have \(I_l+J<K+L\). Hence \(I+J<K+L\). The second arrow applied to the complementary witness gives the reverse.

For \(I\to J\) and \(K\to J\) set \(I_l=0,K_l=1\). By reversing the witness and interchanging \(I,K\) we may suppose \(L\geq J\). Equation \eqref{eq:arrow} gives
\[
 (1-u)I_e+bK+cL=MJ.
\]
Both \(I_e\) and \(K\) must be below \(J\), for otherwise at least two of the three terms have site values at least \(J\), and any two of their coefficients sum to more than \(M\). Hence \(I\leq I_e<J\) and \(K_e\leq K<J\). In the equation for \(K_l\) replace \(K_e,I\) by \(J\) to get a strict upper bound of the form \((1-\lambda)J+\lambda L\), \(0<\lambda<1\). This contradicts \(K_l=1\).
\end{proof}

\subsection{The directed cycle}
\begin{lemma}\label{lem:cycle}
A cycle \(I\to J\to K\to L\to I\) is impossible if each early member is adjacent to the next late member.
\end{lemma}
\begin{proof}
Use \eqref{eq:arrow} and write
\begin{align*}
 J_l&=EJ_e-GK+AL+BI,& E&=1-v,& G&=A+B-v,\\
 L_l&=(1-w)L_e-F_0 I+CJ+DK,& &&F_0=C+D-w.
\end{align*}
The parameters obey \(0<v<A,B<1\) and \(0<w<C,D<1\). We will show \(b/u<A/v\). The same strict increase around the cycle is impossible. The only difficult case is when \(J=J_e\). In that case we first establish
\begin{equation}\label{eq:turn}
 MG<bE.
\end{equation}

Suppose \(J=J_e\), so \(J'=J_l\), and put \(N=MG-bE\). Assume \(N\geq0\). Substitute \(EJ=J'+GK-AL-BI\) in the equations for \(I_l,L_l\), after multiplying both by \(E\). This gives
\begin{align}
 E(1-u)I_e+MBI+(Ec+MA)L&=MJ'+NK+EI_l,\label{eq:first}\\
 EL_l+(EF_0+CB)I&=CJ'+(ED+CG)K\notag\\
 &\quad+E(1-w)L_e-CA L.\label{eq:fourth}
\end{align}
First suppose \(L_l\) sees \(J'\). Collect the terms belonging to the same pair in each row. We obtain
\begin{align*}
 rI_e+HL&=MJ'+NK+sI_l,\\
 eL_l+FI&=CJ'+D_1 K+dL_e
\end{align*}
with all coefficients except possibly \(N\) strictly positive. Here \(H=Ec+MA\), \(F=EF_0+CB\) and \(D_1=ED+CG\). More explicitly, collecting the terms in \eqref{eq:first} yields
\[
 (r,s)=\begin{cases}(E(1-u)+MB,E),&I=I_e,\\
 (E(1-u),E-MB),&I=I_l,\end{cases}
\]
and collecting \eqref{eq:fourth} yields
\[
 (e,d)=\begin{cases}(E,E(1-w)-CA),&L=L_e,\\
 (E+CA,E(1-w)),&L=L_l.\end{cases}
\]
Only \(s\) or \(d\) could fail to be positive. If \(I=I_l\), both \(I_e\) and \(I_l\) see \(J'\): the first by the cycle hypothesis and the second because it was the representative. If \(L=L_e\), both \(L_l\) and \(L_e\) see \(J'\) by the present assumption and the original choice of representatives. In either case the doubled pair and the three other representatives, now using \(J'\), satisfy Lemma~\ref{lem:seven} after doubling the pair containing \(J'\) and one of the two remaining pairs. Choose the latter so that no missing cross edge is introduced; this is possible because only one cross edge may be missing. The two coefficients on the doubled pair must have opposite signs, so \(s>0\) or \(d>0\), respectively.

In either collected row each site on the left sees \(J'\) and \(K\). Thus each left coefficient exceeds both of the first two right coefficients. For example, if the two positive coefficients have magnitudes \(c_1,c_2\) and one negative coefficient has magnitude \(b_0\), the strict comparison with the first positive site gives \(c_1+b_0<c_1+c_2\), hence \(b_0<c_2\). The comparison with the second similarly gives \(b_0<c_1\). This holds unchanged when \(N=0\). At a strict minimum on the last right site the unweighted sum on the left is consequently less than \(J'+K\), after translating the minimum to zero. Set \(L_e=0,I_l=1\). Use the second row for this witness and the first for its complement. Then
\[
 L_l+I<J'+K<I_e+L.
\]
This is impossible since \(I\geq I_e\) and \(L\leq L_l\).

If \(L_l\) does not see \(J'\), only \(L,J\) are marked and the pairs \(I,J,K\) are completely joined to one another. Change the representative of \(J\) to \(J'\), retaining \(L\) as representative. For either of \(I,K\), Lemma~\ref{lem:seven} still applies by using the three doubled pairs \(I,J,K\). After collecting, \eqref{eq:first} reads \(sI_l=rI_e+HL-MJ'-NK\), with \(r,H,M>0\) and \(N\geq0\). The opposite-sign condition on the doubled pair gives \(s>0\). The expression for the old late member therefore has a positive coefficient on the old early member, with coefficients of signs negative, nonpositive, positive on \(J',K,L\). By the observation after \eqref{eq:arrow}, the new arrow is \(I\to L\). A zero coefficient is incompatible with the strict sign pattern.

For \(K_l\), write its old equation as \(K_l=f_0K_e-h_0L+g_0I+j_0J\), with \(f_0,h_0,g_0,j_0>0\). Substituting \(EJ=J'+GK-AL-BI\) and multiplying by \(E\) gives
\[
 EK_l=Ef_0K_e+j_0GK-(Eh_0+j_0A)L+(Eg_0-j_0B)I+j_0J'.
\]
If \(K=K_e\), the coefficient on the old early member is \(Ef_0+j_0G>0\); if \(K=K_l\), collecting leaves \(Ef_0>0\) on the old early member and \(E-j_0G\) on the other side, which is positive by Lemma~\ref{lem:seven}. The coefficients of \(J'\) and \(L\) have strictly positive and strictly negative signs, respectively. If the coefficient of \(I\) is positive, the arrow is to \(L\); if negative, reversing the two members gives the arrow to \(J\). A zero coefficient contradicts \eqref{eq:arrow}. Thus the arrow is to \(J\) or \(L\).

But \(J\to K\) is unchanged. Either \(J,K\) are reciprocal or \(I,K\) share a target, contradicting Lemma~\ref{lem:steer}. This proves \eqref{eq:turn}.

We can now treat both choices of \(J\). Set \(I_e=1,J_l=0\). From \(I_l\leq I\) and \(I_l<1\),
\[
 bK+cL=I_l-(1-u)+MJ<uI+MJ .
\]
Multiply by \(G\) and substitute \(GK=EJ_e+AL+BI\). If \(J=J_e\), use \eqref{eq:turn} to absorb \(MGJ\) into \(bEJ_e\). If \(J=J_l\), the term \(MGJ\) vanishes. In detail, after substitution the left side includes \(bEJ_e+bAL+bBI+cGL\). If \(J=J_e\), then \(MGJ\leq bEJ_e\) by \eqref{eq:turn}; if \(J=J_l\), then \(J=0\). In either case discarding nonnegative terms leaves \(bBI<uGI\), since \(I,L>0\). Thus \(bB<uG\). Thus \((b-u)v<(b-u)B<u(A-v)\), proving \(b/u<A/v\) and the contradiction.
\end{proof}

\begin{proposition}\label{prop:short}
The link of every four-cycle is a forest whose components have diameter at most three.
\end{proposition}
\begin{proof}
If the link contains a four-cycle, take the two opposite pairs of each cycle as our four pairs, with none marked. Each has an arrow, the targets are distinct and there is no reciprocal pair by Lemma~\ref{lem:steer}. The arrows must form the cycle excluded by Lemma~\ref{lem:cycle}.

Suppose the link contains a path \(t,v,s,w,u\) in that order. Use the opposite pairs of the four-cycle and two marked pairs \((v,w),(s,t)\), with the first site of each the representative. Only \(wt\) may be missing between pairs. We claim that \(v\) is early if its pair points to an unmarked pair, and late if it points to the other marked pair.

Write the first arrow as \(I\to J\), with \(I=v\), and suppose its orientation violates the claim. If \(J\) is unmarked, then \(I_l=v\). If \(J\) is marked, then \(I_e=v\). Either way \(I_e\) sees both sites of \(J\), so \(J\) cannot point back. Call its target \(K\) and the remaining representative \(L\). The pairs \(J,K,L\) are fully joined to one another, and \(I_l\) sees both sites of \(K,L\) in either case. Thus \(L\) can point neither to \(J\) nor to \(K\) by the common-target rule. It points to \(I\). Then \(K\) cannot point to \(I\) or back to \(J\), forcing \(K\to L\). All four early-to-next-late edges are present, contradicting Lemma~\ref{lem:cycle}. This proves the claim.

Repeat with the reversed path and the marked pairs \((w,v),(s,u)\), keeping the unmarked representatives fixed. The arrow for the pair containing \(v,w\) and its ordering are unchanged, since the other three representatives have not changed. The claim now imposes the same role on \(w\) as on \(v\), a contradiction. Together with Corollary~\ref{cor:triangle}, this excludes cycles of every length and paths of four edges.
\end{proof}

\section{Counting strict pairs}\label{sec:strictcount}

\begin{proposition}\label{prop:degree}
For \(m\geq2\) the strict graph of \(3m+2\) sites has a vertex of degree at most \(2m+1\).
\end{proposition}

\begin{proof}
Assume the contrary. Each vertex misses at most \(m\) sites, counting itself. In particular an independent set has at most \(m\) members. We first exclude a five-clique. In the notation of \eqref{eq:cell}, the common neighbours of \(Y,T\) other than \(P,Q\) form an independent set containing \(X\), as shown in Section~\ref{sec:seven}. There are at least \(3m+2-2m-2=m\) such sites. Hence there are exactly \(m\) and all possible edges from this set to its complement are present. The analogous set obtained by interchanging \(X,Y\) is disjoint from the first, since its members see \(X\). Two sites from each set form a four-cycle whose link contains the triangle \(T,P,Q\). This contradicts Corollary~\ref{cor:triangle}.

\smallskip
\noindent\emph{Finding the configuration.}
Any three vertices have at least two common neighbours, so by successive extension there is a four-clique \(Q_0\). For \(i\in Q_0\) put in \(B_i\) all exterior sites seeing the other three vertices. The sets \(B_i\) are disjoint and each \(B_i\cup\{i\}\) is independent by the five-clique exclusion. Let \(B=\bigcup_i B_i\) and \(b=|B|\). Summing the four degrees gives
\[
 4(2m+2)\leq12+3b+2(3m-2-b),\qquad b\geq2m.
\]
Within \(B\) every vertex has degree at least \(2m+2-3-(3m-2-b)=b-m+1>b/2\). Thus \(B\) contains a triangle, since the ends of any edge have a common neighbour in \(B\). Pair each vertex of this triangle with the corresponding \(i\). The fourth vertex of \(Q_0\) and these three pairs form a \(K_{1,2,2,2}\).

Call any such subgraph a configuration. Write \(S\) for the singleton and \(P_1,P_2,P_3\) for its three unordered pairs, with the indices used only for discussion. Each pair is independent by the five-clique exclusion. For each \(i\) take the link \(F_i\) of the four-cycle on the two other pairs. Write \(A_i\) for the neighbours of \(S\) in \(F_i\), and \(d_i=|A_i|\). Then \(P_i\subseteq A_i\), and \(2\leq d_i\leq m\) since \(F_i\) is a forest. The sets \(A_i\) are disjoint, since a vertex in two would complete a five-clique with \(S\) and a representative of each pair.

Let \(Y_i\) consist of sites other than \(S\) seeing all four sites of the other pairs and just one site of \(P_i\). Put \(y_i=|Y_i|\), \(Y=\sum_i y_i\). These sets are disjoint. Call \(i\) active when \(y_i>0\). We claim
\begin{align}
 Y&\geq2,\qquad \sum_i d_i+Y\geq2m+4,\label{eq:lower}\\
 d_i+Y&\leq m\qquad (i\text{ active}).\label{eq:upper}
\end{align}

Apart from \(S\), no site sees all six paired vertices, for together with \(S\) it would complete two joined four-cycles. A neighbour of \(S\) must miss a whole pair to avoid a five-clique. Thus a site other than \(S\) sees at most four paired vertices, with one extra allowed on \(\bigcup_iY_i\). Including \(S\) among the target vertices permits one extra also on \(\bigcup_i A_i\). Summing over all sites, with an additional two for \(S\) itself, gives
\[
 6(2m+2)\leq4(3m+2)+2+Y,\qquad
 7(2m+2)\leq4(3m+2)+2+Y+\sum_i d_i.
\]
These are \eqref{eq:lower}.

For active \(i\), just one neighbour \(v\) of \(S\) in \(F_i\) has degree at least two, by Proposition~\ref{prop:short}. This \(v\) belongs to \(P_i\), and its neighbours other than \(S\) are exactly \(Y_i\). Each misses the rest of \(A_i\), by acyclicity. The union of the \(Y_i\) is independent, since any two sites in it see a common triangle with one member of each pair. For two sites in the same \(Y_i\) use the common \(v\). Thus a member of \(Y_i\) misses \(S\), all \(Y\) members of this union counting itself, and \(d_i-1\) members of \(A_i\). This proves \eqref{eq:upper}. In particular every active size \(d_i\) is at most \(m-2\). Every inactive size is at least four by applying \eqref{eq:upper} at some active index and using the bound \(m\) on the third size in \eqref{eq:lower}.

\smallskip
\noindent\emph{Two changes.}
For an active index write \(d=d_i,y=y_i\). Keep the other two pairs fixed. If \(d\geq3\), we may replace \(P_i\) by any two members of \(A_i\setminus\{v\}\). Both are leaves, so the index becomes inactive with the same size \(d\). Hence \(d=3\) cannot occur. Alternatively, take \(v\) as singleton and \(S\) and a member of \(Y_i\) as its new pair. The index is again active and its parameters become \((y+1,d-1)\). In particular \(y=2\) cannot occur either.

\smallskip
\noindent\emph{Balancing the configurations.}

The remaining issue is that a single configuration need not immediately yield a contradiction. We instead assign a signed contribution to its three distinguished indices and sum over all configurations. The weights are chosen so that contributions can be paired in each small tree component of a link. Local balance will force every configuration to attain equality, and the two changes above will then rule out that equality.
For an inactive index assign the contribution \(-w(d_i)\), where
\[
 w(d)=\begin{cases}2/(d-2)&4\leq d\leq m-2,\\0&\text{otherwise}.\end{cases}
\]
For an active index use the contribution \(a(d_i,y_i)\) given by
\[
\begin{array}{c|cc}
 & y=1 & y\geq3\\ \hline
 d=2 &0&1\\
 d\geq4 &1-1/(d-1)&1
\end{array}
\]
and sum the three contributions for each configuration.

The total over all configurations is nonpositive. Distinguish the contributing index, fix the other two unordered pairs and consider the induced link of the four-cycle on them. Each contributing configuration is uniquely specified by a singleton \(S\) in that link and an unordered pair of distinct neighbours of \(S\). Conversely every such choice gives a configuration, since all required cross edges are present. The singleton lies in a tree component of diameter at most three. If the component has at most one nonleaf, every such pair consists of leaves, giving only inactive (nonpositive) contributions.

Otherwise the component is a double star: two adjacent nonleaves \(v,w\), with \(d-1\) leaves at \(v\) and \(e-1\) leaves at \(w\), where \(d,e\geq2\) are their degrees (Figure~\ref{fig:double-star}). With singleton \(v\), choosing \(w\) and one leaf gives an active pair in \(d-1\) ways; the sites counted by \(y\) are precisely the \(e-1\) other neighbours of \(w\). Choosing two leaves instead gives \(\binom{d-1}2\) inactive configurations. Interchanging \(v,w\) gives the other choices. Both degrees occur actively, so \eqref{eq:upper} and the two changes above imply \(d,e\in\{2\}\cup[4,m-2]\). Put \(L(d)=\binom{d-1}2w(d)\); then \(L(2)=0\) and \(L(d)=d-1\) for each permissible \(d\geq4\). The sum of active contributions is
\[
 (d-1)a(d,e-1)+(e-1)a(e,d-1)=L(d)+L(e).
\]
Indeed if both degrees equal two, both sides vanish. If \(d=2<e\), the left side is \(1+(e-1)(1-1/(e-1))=e-1\). If both are at least four, both active weights are one. The inactive contributions sum to \(-L(d)-L(e)\), so each double-star component contributes zero.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(260,82)
\put(100,40){\circle*{5}}\put(160,40){\circle*{5}}
\put(100,40){\line(1,0){60}}
\put(100,40){\line(-2,1){60}}\put(100,40){\line(-1,0){60}}\put(100,40){\line(-2,-1){60}}
\put(160,40){\line(2,1){60}}\put(160,40){\line(1,0){60}}\put(160,40){\line(2,-1){60}}
\put(40,70){\circle*{4}}\put(40,40){\circle*{4}}\put(40,10){\circle*{4}}
\put(220,70){\circle*{4}}\put(220,40){\circle*{4}}\put(220,10){\circle*{4}}
\put(89,49){\makebox(22,10){$v$}}
\put(151,49){\makebox(18,10){$w$}}
\put(0,1){\makebox(81,8){$d-1$ leaves}}
\put(179,1){\makebox(81,8){$e-1$ leaves}}
\end{picture}
\caption{A double-star component of a link. With singleton \(v\), including \(w\) in the chosen pair gives an active choice, while two leaves at \(v\) give an inactive choice. The drawing is schematic.}
\label{fig:double-star}
\end{figure}

On the other hand each individual configuration has nonnegative sum. With three active indices some size is at least four, since three sizes of two give \(\sum_i d_i+Y\leq m+4\) by \eqref{eq:upper}. The sum is positive. With two active indices each has size at least four by \eqref{eq:lower} and \eqref{eq:upper} at the other. Each contributes at least \(2/3\) and the remaining cost is at most one.

With one active index, write \(b,c\) for the inactive sizes. Here \(y=Y\geq3\), so the contribution is one, and \(b+c\geq m+4\). If one weight vanishes the sum of weights is at most one, with equality possible only for \(\{b,c\}=\{4,m\}\). If both weights are positive, then \(b,c\leq m-2\), so \(b,c\geq6\). The sum is at most one, with equality requiring \(b=c=6\) and \(m=8\).

\smallskip
\noindent\emph{Eliminating equality.}
Every configuration must therefore have sum zero. Each has just one active index and \(b+c=m+4\), hence \(d+y=m\). The change of singleton shows \(d-1\geq3\) since the new index is again the sole active one. Replacing the active pair in the original configuration by two leaves makes the size \(d\) inactive. The only possible inactive sizes are \(4,m\) and, for \(m=8\), also \(6\). As \(d\leq m-3\) we obtain \(d=4\) everywhere. The change of singleton now gives \(y+1=4\) and \(m=7\).

Perform two successive replacements by leaves with \(S\) fixed, each time changing the unique active pair. The second replacement is at a different index. The three successive sets of \(y=3\) sites are pairwise disjoint, since each old set misses both sites of the replacement pair and the first replacement pair is retained during the second change.

Indeed a member of \(Y_i\) must see at least one member of every pair. After the active pair is replaced by two leaves, every member of the old \(Y_i\) misses both leaves and is excluded from the new union \(Y\). This remains true after the second replacement because it retains the first replacement pair. The same reasoning separates the second and third unions. All nine sites miss \(S\), whereas \(S\) misses at most \(m-1=6\) other sites. This contradiction proves the proposition.
\end{proof}

\begin{proof}[Proof of the strict and difference-body bounds]
Through six points the result follows from the constructions and Lemma~\ref{lem:ratio}. At seven, a graph with more than \(18\) edges misses at most two edges. If all missing edges share an endpoint there is a six-clique. Otherwise the two missing edges are disjoint, giving a four-cycle joined to a triangle. Both are excluded.

For \(n\geq8\) put \(m=\fl{(n-2)/3}\). Apply Proposition~\ref{prop:degree} on any \(3m+2\) sites. Some vertex has degree in the original graph at most
\[
 2m+1+n-(3m+2)=n-m-1=S(n)-S(n-1),
\]
For completeness, for \(m\geq2\) the formula for \(S\) yields
\[
\begin{array}{c|cccc}
n&3m+1&3m+2&3m+3&3m+4\\ \hline
S(n)&3m^2+3m&3m^2+5m+1&3m^2+7m+3&3m^2+9m+6 .
\end{array}
\]
For \(n=3m+2,3m+3,3m+4\) the successive increments are respectively \(2m+1,2m+2,2m+3\), equal to \(n-m-1\). Delete this vertex and induct, since all surviving strict edges remain strict. The constructions give equality, and \eqref{eq:difference} gives the difference-body result.
\end{proof}

\section{Planar counts and the ordinary graph}\label{sec:plane}
We turn to ordinary edges. Suppose \(X\) is a counterexample to \eqref{eq:a} of smallest size \(n\). Thus \(n\geq9\). Put
\[
 d=\fl{(n-1)/4}.
\]
By deletion every site has degree at least \(A(n)-A(n-1)+1=n-d\), as one checks modulo four. Each site misses at most \(d\) sites counting itself, \(d\geq2\), and \(n>4d\). In particular any four sites have a common neighbour and Corollary~\ref{cor:slab} applies. At \(n=9\) there is at most one missing unordered pair, since \(A(9)=34\). We will use these facts throughout.

\begin{lemma}\label{lem:polygon}
On \(j\geq3\) vertices of a convex polygon a graph of ordinary antipodal pairs has at most \(\fl{3j/2}\) edges. If it contains no four-clique then it has at most three triangles. For \(j=3,4\) the respective edge and triangle bounds in the absence of a four-clique are \((3,1)\) and \((5,2)\).
\end{lemma}
\begin{proof}
Choose linear forms \(h,g\) independent on the plane with \(h\) taking distinct values. Denote its lowest and highest sites by \(L,H\). Form a relation of ordered pairs \((x,y)\) where \(x\) maximises and \(y\) minimises \(g+th\) for some real \(t\). Include \((L,H),(H,L)\) as well. Every antipodal pair is represented, since one may negate and scale its functional. Only \(L,H\) can occur both as a first coordinate (row) and as a second coordinate (column). Indeed a maximum at one parameter and a minimum at another gives an extremum of their difference.

Order the vertices by \(h\). For each cell \((x,y)\) of this relation there is at most one cell \((a,b)\) with \(a>x,b>y\). Neither special cell can enter such a comparison. The maximum inequalities imply that the parameter for \((a,b)\) is at least that for \((x,y)\), and the minimum inequalities give the reverse. Both maxima and both minima thus tie. The common parameter is unique, since \(x\) can tie with a higher maximum only at the right endpoint of its interval of maximality. At that parameter there are at most two vertices on each supporting line. The same rule holds for both inequalities reversed.

Visit the rows in increasing order. In each new row at most two columns can already have occurred. Indeed take the lowest reused column and a previous cell in that column. Every other reused column in the new row gives a cell higher in both coordinates. With \(r\) rows and \(c\) columns we have at most \(c+2r-2\) cells, and similarly at most \(r+2c-2\). Every ordinary edge is represented by exactly one cell except for \(LH\), which is represented twice. Thus averaging the row and column estimates gives at most
\[
 \frac{(c+2r-2)+(r+2c-2)}2-1
 =\frac32(r+c)-3\leq\frac32j
\]
unordered edges. The integer bound follows.

Every triangle contains \(L\) or \(H\), as all remaining vertices are row-only or column-only. A triangle through \(L\) can be written \(L,x,y\) with cells \((x,L),(L,y),(x,y)\). This includes a triangle through both endpoints, using \(H\) in the appropriate role. Among the resulting cells \((x,y)\), all but at most one use the lowest occurring row, by the comparison rule applied to that row's cell in column \(L\). Likewise all but at most one use the lowest occurring column. There are at most three such triangles. The same holds through \(H\).

It remains to consider a triangle \(L,a,b\) avoiding \(H\) and a triangle \(H,c,d'\) avoiding \(L\), written with the row first. For any \(L,x,y\) as above, if \(x\ne H\) then both \((x,L),(a,L)\) lie strictly below \((H,d')\) in both coordinates, so \(x=a\). Similarly \(y=b\) if \(y\ne H\), using \((c,H)\). Thus there is only one triangle at \(L\) alone, and by symmetry only one at \(H\) alone. The remaining possibilities \(L,H,a\) and \(L,H,b\) cannot both occur without a four-clique. This proves the second assertion. The smaller bounds follow by deleting an edge from a complete graph on four vertices.
\end{proof}

\begin{lemma}\label{lem:planes}
Every line contains at most \(d\) sites of \(X\), and every plane contains at most \(2d\).
\end{lemma}
\begin{proof}
On a line only the two extreme sites can be adjacent, so each site has at most one neighbour there. More than \(d\) sites would require every one to have a neighbour, impossible since \(d\geq2\).

Suppose a plane contains \(j>2d\) sites. Each has at least \(j-d>d\) neighbours there. If a site is not a vertex of the planar hull it must be interior to a boundary segment, since it has a neighbour. All supports in the plane through it then lie on the same line, and all its neighbours there on the opposite parallel line. This contradicts the line bound. Thus all \(j\) are vertices and Lemma~\ref{lem:polygon} gives \(j(j-d)\leq2\fl{3j/2}\leq3j\). Since \(j>2d\) and \(j-d\leq3\), we must have \(d=2\) and \(j=5\). But five vertices of degree at least three require at least eight edges, whereas the polygon bound is seven.
\end{proof}

In particular \(X\) spans three-space. A planar four-clique always forms a parallelogram, by applying the zero-coefficient case of \eqref{eq:spread} to its four-site dependence extended by zero at any fifth site. Here only comparisons among the four sites are needed.

\section{Why a smallest counterexample has only vertices}\label{sec:exposed}
Assume some \(x\in X\) is not a vertex. Let \(N\) be its neighbourhood, so \(|N|\geq n-d>3d\). A support at \(x\) will mean an affine functional with minimum zero at \(x\) and maximum one on \(X\). There is a fixed \(y\in X\setminus\{x\}\) at which all these functionals vanish. Indeed express \(x\) as a convex combination of other sites and take any with positive weight. Thus the supports lie in a space of dimension at most two, since they vanish on the line \(xy\).

Call a support a \emph{side} if it vanishes at a member of \(N\). Say that it covers a site if its value there is zero or one. Two independent supports cannot both vanish on a member of \(N\), since it would lie on \(xy\) and hence all supports would vanish there.

\begin{lemma}\label{lem:side}
For any five-clique containing \(x\), a single side covers the clique or the four sites other than \(x\) form a parallelogram.
\end{lemma}
\begin{proof}
The split between two planes in Corollary~\ref{cor:slab} gives such a side. It remains to handle a parallelogram with corner \(x\). Write the other corners as \(a,b,c\), with \(x+c=a+b\). Choose supports \(U,V\) at \(x\) with \(U(a)=V(b)=1\). The relation forces
\[
 (U,V)(x)=(0,0),\quad (U,V)(a)=(1,0),\quad
 (U,V)(b)=(0,1),\quad (U,V)(c)=(1,1).
\]
Thus \(U,V\) are independent sides, and every support is a nonnegative combination of them by evaluation at \(a,b\). A support opposing \(x\) to the fifth point takes value one there and at most one at \(c\). Hence the fifth point must attain one on at least one axis. The corresponding side covers the clique.
\end{proof}

\begin{lemma}\label{lem:covered}
Every member of \(N\) is covered by some side.
\end{lemma}
\begin{proof}
If \(u\in N\) is uncovered, its neighbourhood within \(N\) has size \(m\geq n-2d>2d\). Every triangle there completes a parallelogram with \(u\) by Lemma~\ref{lem:side}. For a fixed edge \(a,b\) there is at most one such third vertex. The possible completions of \(u,a,b\) are \(a+b-u,u+b-a,u+a-b\), and two distinct choices differ by twice a difference between adjacent sites. A witness for that adjacent pair rules this out.

The neighbourhood in question has minimum degree at least \(m-d>m/2\), so it contains a triangle. Every further site in it sees at most one triangle vertex by uniqueness of completion. Summing the three degrees within this neighbourhood gives \(3(m-d)\leq6+(m-3)=m+3\), impossible for \(m\geq2d+1,\ d\geq2\).
\end{proof}

A single side covers at most \(3d\) members of \(N\). Indeed, its top plane contains at most \(2d\) sites. In its zero plane, every support at \(x\) vanishes on the line \(xy\), so the restrictions of all supports to this plane form a space of dimension at most one. If there is a neighbour in the zero plane, some such restriction is positive there. Nonnegativity on \(X\) forces every other nonzero restriction to be a positive multiple of this one. Consequently all neighbours in the zero plane lie on the same extreme parallel line; there are at most \(d\) of them.

By Lemma~\ref{lem:covered} and \(|N|>3d\) there are at least two distinct sides \(U,V\). They are independent, since they have the same normalisation. Choose a neighbour \(a_0\) with \(U(a_0)=0\) and a neighbour \(b_0\) with \(V(b_0)=0\). Independence implies \(V(a_0)>0\) and \(U(b_0)>0\). Every support \(f\) at \(x\) belongs to their two-dimensional span, so write \(f=\alpha U+\beta V\). Evaluation at \(a_0,b_0\), using \(f\geq0\), gives \(\alpha,\beta\geq0\). If both are positive, \(f\) can vanish only where both \(U,V\) vanish, which is impossible at a neighbour. Hence the only normalised sides are \(U,V\) themselves. Moreover any support has \(\beta\leq1\) by evaluation at a site where \(V=1\), since \(U\geq0\). Thus a neighbour in \(U=0\) can attain \(f=1\) only if \(V=1\). The symmetric argument applies in \(V=0\).

Project onto the square by \((U,V)\), calling a fibre a column. We have sites projecting to \((0,0),(1,0),(0,1)\), and every member of \(N\) projects to the union of the edges \(U=1\) and \(V=1\): Lemma~\ref{lem:covered} covers it by one of the two sides, and the preceding argument handles the zero values. Each of the two edges contains a projected member of \(N\) in its relative interior. Otherwise all neighbours would be confined to one top plane and a single corner column, giving at most \(2d+d\) neighbours. See Figure~\ref{fig:projection}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(220,122)
\thinlines
\put(55,12){\vector(1,0){140}}
\put(55,12){\vector(0,1){101}}
\thicklines
\put(55,97){\line(1,0){105}}
\put(160,12){\line(0,1){85}}
\put(55,12){\circle*{4}}
\put(55,97){\circle{6}}\put(160,12){\circle{6}}\put(160,97){\circle{6}}
\put(104,97){\circle*{4}}\put(160,56){\circle*{4}}
\put(16,1){\makebox(42,10){$x:(0,0)$}}
\put(165,3){\makebox(28,9){$(1,0)$}}
\put(19,98){\makebox(29,8){$(0,1)$}}
\put(162,100){\makebox(32,9){$(1,1)$}}
\put(88,106){\makebox(36,8){$v=(b,1)$}}
\put(167,51){\makebox(45,8){$u=(1,a)$}}
\put(198,14){\makebox(12,10){$U$}}
\put(42,112){\makebox(12,9){$V$}}
\end{picture}
\caption{Projection of the neighbours of the nonvertex \(x\). The top and right edges are the only possible locations for members of \(N\). The two open-edge sites \(u,v\) are nonadjacent, and their common neighbours project to the three circled corner columns.}
\label{fig:projection}
\end{figure}

\begin{lemma}\label{lem:open}
No two members of \(N\) projecting to the interiors of different such edges are adjacent.
\end{lemma}
\begin{proof}
Take \(u,v\) projecting to \((1,a),(b,1)\) with \(0<a,b<1\). If they are adjacent, their common neighbourhood in \(N\) has more than \(d\) sites, each with a neighbour there. Every edge \(r,s\) there completes a parallelogram with \(u,v\), since neither side covers both \(u,v\). Projecting the parallelogram identity shows that \(r,s\) occupy the same two columns as \(u,v\). Indeed if \(u+v=r+s\), the coordinate sums force one site on each edge and fix both projections. If \(u+r=v+s\), then \(U(r)\leq b<1\), so \(V(r)=1\), \(V(s)=a\), \(U(s)=1\) and \(U(r)=b\). The other case interchanges \(r,s\). Each of \(u,v\) has at most one neighbour in its own column. This leaves at most two sites in the common neighbourhood, a contradiction.
\end{proof}

Fix \(u,v\) as in the proof. All their common neighbours in \(N\) project to \((1,0),(0,1),(1,1)\). We show that \(u\) sees at most two sites altogether in the columns \((1,0),(1,1)\). Call the sites it sees there targets. A witness minimising at \(u\) and maximising at a target cannot be constant along columns. Otherwise it has the form \(\alpha U+\beta V\) up to a constant. Comparison at \((1,0)\) gives \(\beta\leq0\), ruling out a target at \((1,1)\). For a target at \((1,0)\) we need \(\beta<0\) and \(\alpha\geq0\) by comparison with \((0,0)\), whereas comparison of the minimum with \((0,1)\) gives \(\alpha\leq(1-a)\beta<0\).

Each target must therefore be an endpoint of its column: a nonzero slope along the column makes one endpoint the only possible maximum. If the two columns contain at least three targets, one contains two different targets, necessarily its two endpoints, and the other contains at least one. Take witnesses \(f_1,f_2\) with minimum zero at \(u\) and maximum one at the two endpoints of the first column, respectively. Their slopes along the column have opposite signs. Choose \(\lambda_1,\lambda_2>0\) so that \(g=\lambda_1f_1+\lambda_2f_2\) has zero slope along the columns. Then \(g(u)=0\), \(g\geq0\) on \(X\), and \(g\) is strictly positive at a target in the first column. But \(g\) factors through an affine functional of \((U,V)\). Writing the projection of \(u\) as the strict convex combination \((1,a)=(1-a)(1,0)+a(1,1)\) of the two occupied columns shows that \(g(u)>0\), a contradiction. Thus there are at most two targets in these columns. By symmetry \(v\) sees at most two targets in the columns on \(V=1\).

There are at most four common neighbours in \(N\). The union of the two neighbourhoods within \(N\) omits \(u,v\) by Lemma~\ref{lem:open}. Thus
\[
 2(|N|-d)\leq |N|-2+4,
\]
contrary to \(|N|>3d\) and \(d\geq2\). This proves that every site of \(X\) is a vertex.

\section{Counting ordinary five-cliques}\label{sec:five}
We show that \(X\) must contain a parallelogram which is a four-clique. Suppose it does not. By Section~\ref{sec:exposed}, \(X\) is the vertex set of a three-dimensional polytope, and by Section~\ref{sec:plane} no face contains a four-clique.

\subsection{An upper bound from opposite faces}
By Corollary~\ref{cor:slab}, every five-clique splits between a facet containing a triangle of the graph and its opposite face containing an edge. Indeed three vertices of the clique are noncollinear and determine the supporting plane. For each unoriented normal direction of a facet take the two opposite faces, of sizes \(j,k\). If both are facets use the direction just once. With \(E_j,T_j\) the following bounds on edges and triangles from Lemma~\ref{lem:polygon}, define also a weight \(w_j\).
\[
\begin{array}{c|ccccc}
 j&1&2&3&4&j\geq5\\ \hline
 E_j&0&1&3&5&\fl{3j/2}\\
 T_j&0&0&1&2&3\\
 w_j&0&0&3&11&7(j-2)
\end{array}
\]
The number of five-cliques accounted for in this direction is at most
\[
 T_j E_k+T_k E_j\leq w_j+w_k.
\]

The two products correspond to the two possible placements of the triangle, on the \(j\)-vertex face or on the \(k\)-vertex face. Counting a clique in more than one normal direction does not affect this upper bound. The zero weights for \(j=1,2\) ensure that opposite faces of dimension zero or one incur no additional charge when we sum over facet directions.
To verify the inequality it suffices to substitute \(1\leq j,k\leq5\). Each further unit increase of either size adds at most six on the left and seven on the right. Thus the total number of five-cliques is at most the sum \(W\) of the facet weights, each facet occurring once.

Write \(F\) for the number of facets and put
\[
 C=\sum_{\text{facets}}(j-2),\qquad H=\sum_{\text{facets}}\fl{(j-3)/2}.
\]
Let \(E\) denote the number of edges of the underlying polytope (not antipodal pairs). Every polytope edge has two incident facets, so \(\sum_{\rm facets}j=2E\). Euler's formula gives \(n-E+F=2\), whence \(C=2E-2F=2n-4\). Also \(C+2F=2E\geq3n\), by the minimum polytope degree three. Termwise the table gives
\[
 W\leq7C,\qquad W+5F\leq8C+2H,\qquad 2H+F\leq C.
\]
For \(n=13\) this yields \(F\geq9\) and \(W\leq9C-6F\leq144\). At \(n=14\), \(F\geq9\) and \(H\leq7\), so \(W\leq161\).

For example, at \(n=14\), \(C=24\) and \(2H\leq24-F\leq15\). The integer bound \(H\leq7\) gives \(W\leq8\cdot24+2\cdot7-5\cdot9=161\). At orders \(13\) and \(14\), these refined facet weights improve the bound \(W\leq7C\) sufficiently for the comparison below. For \(n\leq12\), \(d=2\) and each face has size at most four by Lemma~\ref{lem:planes}. In this range direct substitution gives \(T_j E_k+T_k E_j\leq5((j-2)_++(k-2)_+)\), where \(r_+=\max(r,0)\). Hence a bound for the number of unordered five-cliques is
\begin{equation}\label{eq:cap}
 B(n)=
 \begin{cases}
 10(n-2)&9\leq n\leq12,\\
 144&n=13,\\
 161&n=14,\\
 14(n-2)&n\geq15.
 \end{cases}
\end{equation}

\subsection{A lower bound from the graph}
Let \(q_i\) count ordered \(i\)-cliques, and write \(b(D)\) for the common-neighbour count of a clique \(D\). For \(n\geq25\) each partial clique of length \(i=1,2,3,4\) extends in at least \(n-id\) ways, hence respectively in at least \(19,13,7,1\) ways. Thus \(q_5\geq1729n>120B(n)\).

For the remaining orders we use
\begin{equation}\label{eq:ratio}
 (i+1)\sum_{|D|=i} b(D)^2\leq n q_{i+1}+i q_{i+2},
\end{equation}
where the sum is over ordered cliques. Indeed, for each ordered \((i+1)\)-clique \(D'\) sum \(b(D'\setminus\{v\})\) over the \(i+1\) choices of \(v\). A common neighbour of \(D'\) is counted \(i+1\) times and every other site at most once. The sum is at most \(n+i b(D')\). Conversely each \(D\) occurs in \((i+1)b(D)\) extensions with a marked deletion. This proves \eqref{eq:ratio}.

For integers \(b,c\), the product \((b-c)(b-c-1)\) is nonnegative. Equivalently \(b^2\geq(2c+1)b-c(c+1)\). This is an integral linear lower estimate for the square, sharp at the consecutive integer values \(b=c,c+1\). The choices of \(c_i\) below are finite arithmetic certificates; no estimate for the average value of \(b(D)\) is required. Apply this with \(b=b(D)\) and \(c=c_i\). For \(i=1,2,3\) we get
\[
 i q_{i+2}\geq r_i q_{i+1}-s_i q_i,\qquad
 r_i=(i+1)(2c_i+1)-n,\quad s_i=(i+1)c_i(c_i+1).
\]
Put \(a=r_3r_2-2s_3,\ b=a r_1-r_3s_2\). In the table below \(r_3,a,b\) are positive. Successive substitution gives
\[
 6q_5\geq a q_3-r_3s_2q_2\geq b q_2-a s_1 n\geq b Q-a s_1 n,
 \qquad Q=2(\fl{3n^2/8}+5),
\]
since \(q_2\) is twice the edge count. The columns \(L,U\) are \(\cl{(bQ-a s_1n)/6}\) and \(120B(n)\).

To illustrate the calculation, at \(n=14\), with \((c_1,c_2,c_3)=(11,8,5)\), we have
\[
 (r_1,r_2,r_3)=(32,37,30),\qquad(s_1,s_2,s_3)=(264,216,120),
\]
so \(a=870\), \(b=21360\) and \(Q=156\). The lower bound for \(q_5\) is
\[
 \frac{21360\cdot156-870\cdot264\cdot14}{6}
 =19440>19320=120B(14).
\]
This certifies at least \(162\) unordered five-cliques, exactly one above the upper bound. The other rows are verified by the same substitutions.
\[
\begin{array}{rcrrr|rcrrr}
 n&(c_1,c_2,c_3)&Q&L&U&n&(c_1,c_2,c_3)&Q&L&U\\ \hline
 9&(7,6,5)&70&10920&8400&17&(13,9,5)&226&29770&25200\\
 10&(8,6,5)&84&11640&9600&18&(14,10,6)&252&30240&26880\\
 11&(9,7,5)&100&13440&10800&19&(14,10,6)&280&38640&28560\\
 12&(9,7,5)&118&17760&12000&20&(15,11,6)&310&47520&30240\\
 13&(10,7,5)&136&17814&17280&21&(16,11,6)&340&48552&31920\\
 14&(11,8,5)&156&19440&19320&22&(16,11,6)&372&51040&33600\\
 15&(11,8,5)&178&22940&21840&23&(17,12,7)&406&59760&35280\\
 16&(12,9,5)&202&29382&23520&24&(18,12,7)&442&73763&36960
\end{array}
\]
In every row the lower bound exceeds the upper bound. This contradiction proves that \(X\) contains a parallelogram four-clique.

\section{The parallelogram and the enclosing prism}\label{sec:prism}
Choose a parallelogram four-clique as above. Take an affine witness \(U\) opposing one corner to the next, and \(V\) opposing the first corner to the other adjacent corner, both normalised to \([0,1]\). As in Lemma~\ref{lem:side}, the four projections are the corners of the unit square. Take for \(Z\) a nonconstant affine form vanishing on the parallelogram. Then \(U,V,Z\) are affine coordinates. The set \(X\) lies in the vertical square prism, and the only sites at height zero are the four original corners, since all sites are vertices.

Write \(\mathcal C\) for all sites projecting to corners and \(\mathcal P,\mathcal Q\) for the remaining sites at positive and negative height respectively. Use \(C,P,Q\) for their sizes. Each of the four corner columns contains one or two sites, since no three vertices are collinear. Subscripts \(0,1\) restrict a set or count to the row \(V=0,1\), respectively. We may reflect or interchange horizontal coordinates and reverse height.

Thus \(C\) counts all sites projecting to the four corners, at any of the permitted heights, while \(P,Q\) count only noncorner vertices. In particular \(4\leq C\leq8\) and \(n=C+P+Q\). We use the original four corners in the plane \(Z=0\) as comparison points throughout the argument (Figure~\ref{fig:prism}).

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(260,148)
\thinlines
\put(48,70){\line(1,0){110}}\put(48,70){\line(2,1){64}}
\put(112,102){\line(1,0){110}}\put(158,70){\line(2,1){64}}
\multiput(48,26)(0,4){23}{\circle*{0.7}}
\multiput(158,26)(0,4){23}{\circle*{0.7}}
\multiput(112,58)(0,4){23}{\circle*{0.7}}
\multiput(222,58)(0,4){23}{\circle*{0.7}}
\put(48,70){\circle*{4}}\put(158,70){\circle*{4}}\put(112,102){\circle*{4}}\put(222,102){\circle*{4}}
\put(103,115){\circle*{5}}
\multiput(103,73)(0,4){10}{\circle*{0.8}}
\put(190,45){\circle*{5}}
\multiput(190,49)(0,4){9}{\circle*{0.8}}
\put(112,119){\makebox(35,9){$x_0\in\mathcal P$}}
\put(197,36){\makebox(34,9){$y\in\mathcal Q$}}
\put(125,57){\makebox(38,9){$V=0$}}
\put(186,103){\makebox(30,8){$V=1$}}
\put(15,16){\vector(1,0){29}}\put(15,16){\vector(2,1){22}}\put(15,16){\vector(0,1){25}}
\put(43,9){\makebox(10,9){$U$}}\put(37,30){\makebox(10,8){$V$}}\put(4,41){\makebox(10,8){$Z$}}
\put(60,62){\makebox(40,8){$Z=0$}}
\end{picture}
\caption{The square prism with four original height-zero corners and vertical columns. The illustrated positive and negative sites indicate the restrictions on corner contacts; the drawing is not an admissible counterexample.}
\label{fig:prism}
\end{figure}

\subsection{Contacts}
Write a witness, up to an additive constant, as \(f(U,V,Z)=aU+bV+cZ\). A positive-height maximum requires \(c\geq0\): if \(c<0\), some height-zero corner has value at least \(aU+bV\), strictly above the value at the site. Similarly a positive-height minimum requires \(c\leq0\). Thus a witness for two members of \(\mathcal P\) must have \(c=0\) and is therefore a nonconstant horizontal functional. At its maximum and minimum on the square, any horizontal coordinate with nonzero coefficient must take opposite endpoint values. Hence the two sites project to opposite edges of the square. The same holds within \(\mathcal Q\).

Now consider a site of \(\mathcal P_i\) and a site of \(\mathcal C_i\), choosing the witness to maximise at the former. Again \(c\geq0\). If \(c=0\), the maximum at an intermediate \(U\) on the row \(V=i\) forces \(a=0\). The two sites would then have the same witness value, which cannot separate them. Consequently \(c>0\), and the minimum in a corner column must be its lowest site. This permits at most one contact in each of the two incident columns. If the projection of the positive site is interior to the square, a nonconstant horizontal functional cannot attain its maximum there; the same lowest-site restriction holds in all four columns. Reversing height gives the highest-site restriction for \(\mathcal Q\).

\begin{lemma}\label{lem:chord}
Let \(x=(t,0,h)\), \(y=(u,v,-k)\) be sites with \(0<t<1,\ h,k>0,\ v<1\). If both see \((0,0,0)\), then
\[
 \max(h,k)\leq kt+hu .
\]
In particular \(u=0\) is impossible. If both see both endpoints of the bottom edge at height zero, then \(h=k\) and \(t=1-u\).
\end{lemma}
\begin{proof}
Use a witness \(f\) with value zero at the origin and one at \(x\). Its horizontal coefficients \(a,b\) satisfy \(a,b\geq0,\ a+b\leq1\). Cancelling the height term gives
\[
 k\leq kf(x)+hf(y)=a(kt+hu)+bhv\leq\max(kt+hu,hv).
\]
A witness for \(y\) gives the same bound with \(h\) on the left. Since \(hv<h\), the first claim follows. With the other endpoint available, reflect \(U\) to get also \(\max(h,k)\leq k(1-t)+h(1-u)\). Adding forces equality and \(h=k\), whence \(t+u=1\).
\end{proof}

\subsection{Opposite occupied edges}
Suppose \(\mathcal P_0,\mathcal P_1\) are both nonempty and choose \(x_0,x_1\) in them. No member of \(\mathcal P\) sees both. We first show that \(\mathcal Q\) has no site on either open perpendicular edge, meaning \(U=0\) or \(1\) with \(0<V<1\).

If it had sites on both, take one on each together with \(x_0,x_1\). A common neighbour must project to a corner, by the restriction on same-sign contacts. Every corner column is incident to one chosen positive row site and one chosen negative perpendicular-edge site. By the contact restrictions, a common neighbour in that column has to be both its lowest and its highest site. The column must therefore be a singleton, necessarily the original corner at height zero. But the incident positive and negative sites cannot both see that corner by Lemma~\ref{lem:chord} with \(u=0\), after reflection if necessary. This contradicts \(n>4d\). If just one perpendicular edge is occupied in \(\mathcal Q\), take a site there together with \(x_0,x_1\). No member of \(\mathcal Q\) sees the chosen negative site, since the opposite edge is empty in \(\mathcal Q\). The common neighbours must therefore project to corners. The two corners on the occupied edge are excluded as before. At the other two, only the lowest site of each column is available. But the three chosen sites have at least \(n-3d>d\geq2\) common neighbours.

The rows of \(x_0,x_1\) in the adjacency matrix give
\begin{align}
 P+C_0&\leq d+P_1+2,\qquad P+C_1\leq d+P_0+2,\notag\\
 P+C+(P-P_0-P_1)&\leq2d+4.\label{eq:rows}
\end{align}
Indeed \(x_0\) can see only \(\mathcal P_1\) within \(\mathcal P\) and at most two sites of \(\mathcal C_0\), and likewise for \(x_1\).

Suppose \(y\in\mathcal Q\) projects to the interior. It cannot see any other member of \(\mathcal Q\), and can see at most one site in each corner column. Since it misses at most \(d\) sites, including itself, we obtain \(Q+C\leq d+4\), and hence \(P\geq n-d-4\). For \(n\geq10\) this implies \(P\geq2d\): for \(d=2\) use \(n\geq10\), while for \(d\geq3\) use \(n\geq4d+1\).

For \(n=9\) we have \(d=2\) and \(P\geq3\). A third positive noncorner site cannot see both \(x_0\) and \(x_1\), so there is a missing pair internal to \(\mathcal P\). This accounts for the only allowed missing pair at order nine. The site \(y\) must therefore see every other site, implying \(Q=1\) and \(C\leq4\). Since \(C\geq4\), it follows that \(C=4\) and \(P=4=2d\).

In either case combine \(P\geq2d\) and \(C\geq4\) with the preceding row inequalities. Equality is forced: \(P=2d\), \(C=4\), and \(P=P_0+P_1\). The two independent rows satisfy \(P_i\leq d\), so both have size \(d\). Each row site already misses \(d\) sites within its row (counting itself) and must see every site outside it, in particular all four original corners. For \(n\geq10\), \(Q=n-2d-4\geq d\), and \(Q+C\leq d+4\) gives \(Q=d\). The site \(y\) has used its entire miss allowance within \(\mathcal Q\), so it too sees all four corners. We obtained this conclusion directly when \(n=9\).

Now every member of \(\mathcal P_0\) and the fixed site \(y\) see both endpoints of the row \(V=0\) at height zero. Lemma~\ref{lem:chord} forces each of these positive sites to have the same height as the depth of \(y\) and the same horizontal coordinate complementary to that of \(y\). They are therefore identical, contradicting \(P_0=d\geq2\).

Consequently \(\mathcal Q\) lies entirely on \(V=0,1\). Some site has \(0<V<1\) by Lemma~\ref{lem:planes}, so it belongs to \(\mathcal P\). Applying the conclusion just obtained with the signs reversed shows that \(\mathcal Q\) cannot occupy both rows. Thus \(Q\leq d\). From \eqref{eq:rows}, since \(P-P_0-P_1\geq1\), we get \(n\leq3d+3\). With \(n>4d\) this leaves only \(d=2,n=9\). But the site with intermediate \(V\) misses both \(x_0,x_1\), impossible at nine. We have excluded opposite occupied edges in either sign, in either direction.

\subsection{The last corner count}
Both \(\mathcal P,\mathcal Q\) are now independent and have size at most \(d\). An interior projection in \(\mathcal P\) would give \(P+C\leq d+4\) and \(n\leq2d+4\), a contradiction. The other sign is identical. Thus each noncorner site projects to an open edge and sees at most six sites in \(\mathcal C\), at most one in each incident column and two in each of the other columns. We have
\[
 P+C\leq d+6,\qquad Q+C\leq d+6,
\]
These inequalities also hold for an empty group because \(C\leq8\leq d+6\). Thus \(n=P+Q+C\leq2d+6\). Together with \(n>4d\) this forces \(d=2\) and \(n=9\) or \(10\). Neither group can be empty, since then the inequality for the other group gives \(n\leq d+6=8\). Moreover \(C\geq6\): if \(C\leq5\), the bounds \(P,Q\leq2\) force \(n=9\), \(C=5\), and \(P=Q=2\). The two independent groups would already account for two missing pairs, contrary to the order-nine bound.

Every noncorner site must see all of \(\mathcal C\). For suppose, for instance, a site of \(\mathcal P\) misses a corner site. Its independent group contributes \(P\) misses counting itself, and the corner is one further miss. Thus \(P=1\). The inequality \(Q+C\leq8\) gives \(n\leq9\), so \(n=9\). The missing corner pair uses up the unique possible missing unordered pair; hence \(Q=1\) as well, and the negative site sees all of \(\mathcal C\). Its contact bound of six gives \(C\leq6\) and hence \(n\leq8\), a contradiction. The symmetric case is identical.

By Lemma~\ref{lem:planes} each horizontal coordinate takes a strictly intermediate value somewhere. Thus two perpendicular open edges are occupied: a site with intermediate \(U\) must project to a horizontal open edge, and a site with intermediate \(V\) to a vertical open edge, since no interior projection remains. Any such horizontal and vertical edge meet at a corner. Each forces both incident columns to be singletons by the contact restriction. This covers three columns and leaves at most two sites in the fourth, contradicting \(C\geq6\). There is no smallest counterexample. Together with Section~\ref{sec:construction}, this completes the proof of Theorem~\ref{thm:main}.

\section{Two constructions for the strict minimum}\label{sec:minexamples}
For the rest of the argument \(X=\vertx P\), where \(P\) is a \(d\)-dimensional polytope, and \(G\) denotes its strict antipodal graph. We write \(E=e(G)=\sa(X)\). All extrema of functionals are taken on the whole polytope unless a smaller set is specified. One may work with affine functionals throughout, since subtracting the constant term preserves all comparisons.

The following elementary obstruction explains how a vertex can have few partners. If there is a vector \(w\ne0\) with \(x+w,z+w\in P\), then \(xz\) cannot be a strict pair. Indeed, for a functional with unique maximum \(x\) and unique minimum \(z\), the first displacement would require a negative value on \(w\), the second a positive one. We shall use this observation to check the examples of \cite[Theorem~2.3, pp.~21--22]{MMNST}, and prove its converse when we come to projection.

\subsection{A simplex and extra vertices beyond one facet}
Take a simplex with vertices \(v_0,\ldots,v_d\), and write \(\lambda_0,\ldots,\lambda_d\) for its barycentric coordinates. Thus the \(\lambda_i\) are affine functions summing to one, with \(\lambda_i(v_j)\) equal to one if \(i=j\) and zero otherwise. For \(k=1\) the simplex itself suffices. For \(2\leq k\leq d\) put
\[
 p_j=\frac1d\sum_{\ell=1}^d v_\ell+\varepsilon(v_j-v_0),
 \qquad 1\leq j\leq k-1,\qquad \varepsilon=\frac1{10d}.
\]
At each \(p_j\) the zeroth coordinate is \(-\varepsilon\). The other coordinates are \(1/d\), except for \(\lambda_j=1/d+\varepsilon\). In particular each \(v_i\) still uniquely maximises \(\lambda_i\), and \(\lambda_i-\lambda_j\) witnesses the pair \(v_i v_j\) for \(i\ne j\). Indeed its absolute value at the added sites is at most \(1/d+2\varepsilon<1\). The functional \(-\lambda_0+\varepsilon\lambda_j\) has unique maximum at \(p_j\) and unique minimum at \(v_0\). At \(p_j\) its value is \(\varepsilon+\varepsilon(1/d+\varepsilon)\), larger than the value at any other added site and larger than the greatest original value \(\varepsilon\). These witnesses also prove that all the displayed sites are vertices.

For \(1\leq i\leq d\) the shift \(\varepsilon(v_0-v_i)\) sends \(v_i\) into the simplex and does the same for every \(p_j\). In fact it raises the zeroth coordinate to zero at each \(p_j\) and reduces the \(i\)-th by \(\varepsilon\), leaving all coordinates nonnegative. This excludes all pairs between \(v_i\) and added sites, as well as all pairs between added sites. We have a clique of order \(d+1\) and \(k-1\) vertices joined only to \(v_0\), giving exactly \(U(d,k)\) edges.

\subsection{Pyramids over a cross-polytope}
In the standard basis take
\[
 X=\{\pm e_i:1\leq i\leq k\}\ \cup\ \{e_j:k<j\leq d\}.
\]
The first \(2k\) vertices form the base. Each successive point lies outside the preceding affine hull, so it makes a pyramid and preserves all earlier vertices. On the base each opposite pair is strict by the corresponding coordinate functional. For two distinct nonopposite base vertices \(u,v\) the common shift \(-u-v\) takes them to \(-v,-u\). Hence only opposite pairs are strict on the base.

An affine functional on a pyramid base extends with any prescribed value at the apex. Choosing the value strictly between its two extreme values preserves each old strict pair. To join the apex to a given base vertex, take a functional uniquely minimised at that vertex and extend it with a value above its maximum. Iterating, we miss exactly the \(\binom{2k}{2}-k=2k(k-1)\) nonopposite base pairs. This gives the count \(V(d,k)\), also when \(k=d\) and there are no apices.

\subsection{Where the smaller count changes}
For \(d=5\), \(n=8\), the bounds recorded in \cite[Corollary~2.19]{MMNST} are \(15\leq L_5(8)\leq17\). Here \(U(5,3)=17\) and \(V(5,3)=16\), so Theorem~\ref{thm:minimum} gives \(L_5(8)=16\).

Now fix \(k=4\) and increase \(d\). The following values illustrate all three comparisons in \eqref{eq:switch}. The two rightmost columns use the lower bound proved in Section~\ref{sec:minbound}.
\[
\begin{array}{cc|rr|rr}
 d & n & U(d,4) & V(d,4) & L_d(n) & \min|\vertx(P-P)|\\ \hline
 6 & 10 & 24 & 21 & 21 & 42\\
 7 & 11 & 31 & 31 & 31 & 62\\
 8 & 12 & 39 & 42 & 39 & 78
\end{array}
\]
For instance, in dimension six the four-dimensional cross-polytope starts with four strict pairs. The two new apices contribute eight and nine respectively. In dimension seven one more apex contributes ten, so the count reaches that of the simplex with three extra vertices. In dimension eight the simplex construction is smaller. More generally \(L_d(d+4)=D_d+3\) for \(d\geq7\).

\section{Components and projections of the strict graph}\label{sec:mingeometry}
Every vertex of \(P\) has a strict partner. Start with a functional uniquely maximised there, and perturb it to have distinct values at all vertices. This is possible since the maximum condition is open and the ties to be avoided lie in finitely many proper hyperplanes of the dual space. At \(2d\) vertices the cross-polytope shows that the graph can be a matching. We first explain why a disconnected graph requires at least that many vertices.

\begin{lemma}\label{lem:minconnected}
If a connected component \(C\) of \(G\) has affine dimension \(r<d\), then
\[
 |X\setminus C|\geq(r+1)(d-r),\qquad
 |X|\geq(r+1)(d-r+1).
\]
In particular \(G\) is connected for \(|X|<2d\).
\end{lemma}

\begin{proof}
Translate one point of \(C\) to the origin. Put \(U=\operatorname{aff}C\), let \(\pi\) be the quotient map onto \(W=\R^d/U\), and put \(q=d-r=\dim W\) and \(Z=X\setminus C\). Since every vertex has a partner, \(r\geq1\).

First choose \(r\) edges of \(C\) so that any choice of one interior point on each of their segments gives \(r\) affinely independent points. To do this, grow a tree from a single vertex, adding one new vertex at a time along an edge, until it spans \(C\). Retain just the edges for which the new vertex increases the affine dimension of the visited set. Each increase is by one. The old endpoint is in the previous affine span and the new endpoint is outside it. Every interior point on the new segment therefore lies outside that span, which contains all previously chosen points.

Fix one retained edge \(xy\). We claim that at least \(q\) different lines through zero in \(W\) have the following property. There are \(b,c\in Z\) projecting to opposite nonzero rays on the line such that the open segments \(bc\) and \(xy\) meet. It suffices to show that for every nonzero linear form \(g\) on \(W\) there is such a line outside its kernel. Indeed a proper subspace containing all the lines would be annihilated by some nonzero form.

Write \(G_0=g\circ\pi\). It vanishes on \(C\) and is nonzero somewhere on \(Z\), since \(X\) spans. Choose a linear functional \(f\) with unique maximum \(x\) and unique minimum \(y\). Within this open set choose \(f\) nonzero on every nonzero vector of the form
\begin{equation}\label{eq:mintie}
 G_0(c)(b-x)-G_0(b)(c-y),\qquad b,c\in Z.
\end{equation}
Again only finitely many proper hyperplanes are excluded.

Increase \(t\) from zero in the functional \(f+tG_0\). The two extreme values on \(C\) remain fixed. A site \(b\) with \(G_0(b)>0\) reaches \(f(x)\) at time \((f(x)-f(b))/G_0(b)\), and a site \(c\) with \(G_0(c)<0\) reaches \(f(y)\) at time \((f(y)-f(c))/G_0(c)\). Take the least of these positive times. At this time at least one extreme value is tied by an outside vertex, and neither has been passed.

Both extreme values must now be tied. Indeed, if only the maximum is tied, add a sufficiently small positive multiple of a functional uniquely exposing one of the tied outside maximisers. This makes that maximiser unique while preserving the unique minimum at \(y\), giving an edge out of \(C\). The same argument with signs reversed rules out a tie only at the minimum.

Take an upper tie \(b\) and a lower tie \(c\). The equations
\[
 f(b-x)=-tG_0(b),\qquad f(c-y)=-tG_0(c)
\]
show that \(f\) vanishes on the vector in \eqref{eq:mintie}. By the choice of \(f\) that vector is zero. Since \(G_0(b)>0>G_0(c)\), putting \(\lambda=-G_0(b)/G_0(c)>0\) gives
\[
 \frac{b+\lambda c}{1+\lambda}=\frac{x+\lambda y}{1+\lambda},
 \qquad \pi b=-\lambda\pi c\ne0 .
\]
The common point is interior to both segments, and \(g(\pi b)\ne0\). This proves the claim for \(xy\).

For each retained edge choose \(q\) such lines and one intersection point for each line. A line can serve several edges, so we must count how often it can be used. For a used line \(\ell\) let \(t_\ell\) count the retained edges assigned to it and \(m_\ell\) the points of \(Z\) projecting to \(\ell\setminus\{0\}\). The affine span of these \(m_\ell\) points has dimension at most \(m_\ell-1\) and projects onto \(\ell\), since it contains points on opposite projected rays. Its intersection with \(U\) therefore has dimension at most \(m_\ell-2\). This intersection contains \(t_\ell\) affinely independent points by the tree construction. Thus \(t_\ell\leq m_\ell-1\). Different lines use disjoint sets of outside points, and there are at least \(q\) used lines. Consequently
\[
 |Z|\geq\sum_\ell m_\ell\geq\sum_\ell(t_\ell+1)\geq rq+q .
\]
Adding \(|C|\geq r+1\) gives the second inequality.

If the graph were disconnected with fewer than \(2d\) vertices, a smallest component would have fewer than \(d\) vertices. Its dimension would satisfy \(1\leq r<d\), whence
\[
 |X|\geq(r+1)(d-r+1)=2d+(r-1)(d-r-1)\geq2d,
\]
a contradiction.
\end{proof}

\subsection{Projection at a nonedge}
We use the projection method of \cite[Lemma~2.2 and Propositions~2.10 and~2.13]{MMNST}. The important point for the induction is that we can count the degrees of \emph{both} ends of a nonedge, at a cost of at most one projected pair. In what follows a nonedge always consists of two distinct vertices.

\begin{lemma}\label{lem:minprojection}
Mark one vertex \(x\), or mark two vertices \(x,z\) forming a nonedge. There is a projection along a line onto a space of dimension \(d-1\) such that, writing \(Y\) for the vertices of the projected polytope and \(N=|X|\), we have
\begin{equation}\label{eq:minsingle}
 |Y|\leq N-1,\qquad E\geq\sa(Y)+\deg x .
\end{equation}
With two marks \eqref{eq:minsingle} holds for either mark and moreover
\begin{equation}\label{eq:mindouble}
 |Y|\leq N-2,\qquad E\geq\sa(Y)+\deg x+\deg z-1 .
\end{equation}
\end{lemma}

\begin{proof}
Choose a nonzero vector \(w\) along which each mark can move, so \(x+w\in P\) and, if present, \(z+w\in P\). With one mark take the difference from \(x\) to any other vertex. To justify the choice with two marks consider all vectors \(u-v\) with \(u,v\in X\) and \((u,v)\ne(x,z)\). If \(x-z\) lay outside their convex hull, strict separation would give a functional larger at \(x-z\) than at every such difference. Comparing with \(u-z\) and \(x-v\) would make \(xz\) a strict pair.

Thus \(x-z\) is a convex combination of the listed differences. Taking the same combination of their first and second entries gives \(u_0,v_0\in P\) with \(u_0-v_0=x-z\). We have \(w=u_0-x=v_0-z\ne0\), since otherwise extremality of \(x\) and \(z\) would force every term of positive weight to have entries \(x,z\), the very pair omitted.

Project along \(w\). The dimension drops by one since \(P\) is full dimensional. Two marks have distinct images. Otherwise they would be endpoints of the same chord parallel to \(w\), and the forward endpoint could not move in direction \(w\). Over a point of \(Y\) the fibre in \(P\) is an exposed face, as is seen by pulling back an exposing functional. It lies in a line, so is a vertex or an edge. We call the fibre single or double according to its number of vertices. A mark in such a fibre must be the lower endpoint of a double fibre, with height measured by a linear form taking value one on \(w\). Hence after removing all marks there is still a representative of every projected vertex. This proves the size bounds even when some marks project to nonvertices.

Pull back a functional witnessing a strict pair in \(Y\). Its maximum and minimum faces are the corresponding fibres. Adding a small positive multiple of height selects the upper endpoint in the maximum fibre and the lower endpoint in the minimum fibre. A small negative multiple makes the reverse selections. In a single fibre both endpoints mean the same site. The gaps to all competing vertices outside the extreme fibres are positive, so both tilts give strict pairs in \(X\). The lifts are distinct if either fibre is double, and lifts of different projected pairs are always distinct.

We can therefore lift every projected pair avoiding one mark. With two marks we can avoid both unless the projected pair joins their two images. Discarding that one possible pair leaves at least \(\sa(Y)-1\) edges disjoint from the marks. The two incident edge sets are disjoint because \(xz\) is a nonedge. Adding their sizes gives \eqref{eq:mindouble}, and counting with just one mark gives \eqref{eq:minsingle}.
\end{proof}

\begin{lemma}\label{lem:minlift}
Suppose \(2\leq k\leq d-2\) and \(E\leq D_d+k-2\). For either projection of Lemma~\ref{lem:minprojection}, a strict clique of order \(d\) in \(Y\) lifts to one of order \(d\) in \(X\) avoiding all marks.
\end{lemma}

\begin{proof}
Put \(M=\binom d2=D_{d-1}\). If two clique fibres were double, each of the \(2d-3\) edges meeting at least one of their two projected vertices would have two distinct lifts. Counting one lift of every other clique edge would give
\[
 E\geq M+2d-3>D_d+k-2 .
\]
Thus at most one clique fibre is double. Choose its upper endpoint if it occurs and use the unique sites of the other fibres. These sites avoid all marks. Each single fibre is joined to both ends of the double one by the two tilts, so the chosen vertices form the required clique.
\end{proof}

\section{The sharp lower bound for strict pairs}\label{sec:minbound}
The projection inequalities lead to a choice. If every nonedge has small degree sum, a count around a vertex of maximum degree bounds the total number of edges from above. This conflicts with the lower bound inherited from the projection. If some nonedge has large degree sum, its projection must have very few edges. We will arrange the induction so that in this situation the projected graph contains a large clique.

\subsection{Two graph estimates}
Write \(N,E,\Delta\) for the numbers of vertices and edges and the maximum degree of a simple graph. For real \(p,t\) put
\[
 f_{N,p}(t)=\frac{t(t-1)+(N-1-t)(p-t)}{2}.
\]

\begin{lemma}\label{lem:minest}
Suppose \(N\geq2\), \(E\geq m+\Delta\), every nonedge has degree sum at most \(p\), and \(\Delta\leq u\) with \(u\geq p/2\). Then
\[
 m\leq\max\{f_{N,p}(p/2),f_{N,p}(u)\}.
\]
\end{lemma}

\begin{proof}
The degree sum is at most \(N\Delta\). For a second bound take a vertex of degree \(\Delta\). The \(\Delta+1\) vertices in its closed neighbourhood have degree at most \(\Delta\), and each of the other \(N-1-\Delta\) vertices has degree at most \(p-\Delta\). Dividing the two bounds by two and subtracting \(\Delta\) gives
\[
 m\leq E-\Delta\leq
 \min\{(N-2)\Delta/2,f_{N,p}(\Delta)\}.
\]
For \(\Delta\leq p/2\) use the first term, which is at most \((N-2)p/4=f_{N,p}(p/2)\) for \(N\geq2\). For \(p/2\leq\Delta\leq u\) use convexity of the quadratic \(f_{N,p}\).
\end{proof}

\begin{lemma}\label{lem:minhigh}
Suppose \(d\geq4\) and \(E<\binom d2+2d-3\). Call a nonedge large if its degree sum is at least \(d+2\). If there is a large nonedge and for every such nonedge a \(d\)-clique avoids both endpoints, then the graph contains a \((d+1)\)-clique.
\end{lemma}

\begin{proof}
Choose a large nonedge, one endpoint \(x\) of degree at least three, and a \(d\)-clique \(K\) avoiding its two ends. If \(x\) sees all of \(K\) we are done. Otherwise take \(a\in K\) missed by \(x\). Since \(\deg a\geq d-1\), the nonedge \(xa\) is large. A \(d\)-clique avoiding \(x,a\) contains a vertex \(b\) outside \(K\). If \(b\) sees all of \(K\) we are done again. Otherwise \(b\) misses some \(c\in K\). Both have degree at least \(d-1\), and \(2d-2\geq d+2\). A \(d\)-clique avoiding \(b,c\) together with the edges incident to these two nonadjacent vertices would give at least \(\binom d2+2d-2\) edges, a contradiction.
\end{proof}

\subsection{The induction and its stronger assertion}
We prove the lower bound \(E\geq F(d,k)\) for \(N=d+k\), \(1\leq k\leq d\), by induction on \(d\). Write
\[
 a=d-3k/2 .
\]
For \(k\geq2\) and \(a\geq1/2\) we prove the following statement at the same time.
\begin{quote}
If \(N=d+i\) with \(1\leq i\leq k\) and \(E\leq F(d,k)-1\), then \(G\) contains a clique of order \(d+1\).
\end{quote}
The upper limit \(k\) in this assertion is fixed even when \(i\) is smaller. The projected polytope can lose more vertices than the marks alone, and the assertion must still apply after such a loss.

Here \(d\geq4\) and \(k\leq d-2\), since \(d-k\geq(k+1)/2\) is integral. At \(i=k\) the assertion implies the desired lower bound. Indeed \(N<2d\), so Lemma~\ref{lem:minconnected} gives connectivity. Contract the clique to one vertex. The resulting connected graph on \(k\) vertices has at least \(k-1\) edges. Together with the \(D_d\) edges in the clique this gives \(E\geq U(d,k)\geq F(d,k)\), a contradiction.

For \(k=1\) a simplex has every pair strict. For \(k=d\) every vertex has a partner, giving \(E\geq d=V(d,d)=F(d,d)\). These cases settle \(d=2\) and the endpoints in every subsequent dimension. Now suppose \(2\leq k\leq d-1\) and assume both assertions in dimension \(d-1\). Put \(M=D_{d-1}=\binom d2\).

For \(1\leq j\leq h\leq d-1\) the induction hypothesis gives
\begin{equation}\label{eq:minfloor}
 L_{d-1}(d-1+j)\geq\min\{M,V(d-1,h)\}.
\end{equation}
In fact \(U(d-1,j)\geq M\), and \(V(d-1,j)\) is concave in \(j\) with value \(M\) at \(1\). Thus its minimum on \([1,h]\) occurs at an endpoint. A projected polytope has dimension \(d-1\) and hence at least \(d\) vertices, so the index \(j\) in this argument is always at least one.

At the target size \(N=d+k\), a vertex adjacent to all the others already proves the bound. Project at that vertex. By \eqref{eq:minsingle} the projection has at most \(d+k-1\) vertices, so \eqref{eq:minfloor} with \(h=k\) gives
\begin{equation}\label{eq:minuniversal}
 E\geq d+k-1+\min\{M,V(d-1,k)\}=F(d,k).
\end{equation}
For the equality use \(M+d=D_d\) and \(V(d,k)-V(d-1,k)=d+k-1\).

\subsection{The numerical bound when \texorpdfstring{\(a\leq0\)}{a is nonpositive}}
By \eqref{eq:switch}, \(F(d,k)=V(d,k)\) in this case. Suppose to the contrary that \(E\leq V(d,k)-1\) at size \(N=d+k\). By \eqref{eq:minuniversal} no vertex is universal. Put
\[
 m=\min\{M,V(d-1,k-1)\},\qquad p=V(d,k)-m.
\]
For any nonedge \(xz\) we can use the projection with both ends marked. It has at most \(N-2=(d-1)+(k-1)\) vertices, hence at least \(m\) strict pairs by \eqref{eq:minfloor}. Inequality \eqref{eq:mindouble} now gives \(\deg x+\deg z\leq p\). Taking \(x\) of maximum degree and \(z\) a non-neighbour, \eqref{eq:minsingle} for that same projection gives \(E\geq m+\Delta\). Also \(\Delta\leq p-1\), since \(z\) has a partner.

If \(a=0\) then \eqref{eq:switch} gives \(m=M\) and \(p=d\), since \((d-1)-3(k-1)/2=1/2\). With \(u=d-1\) the two values in Lemma~\ref{lem:minest} are
\[
 f_{N,d}(d/2)=\frac{(N-2)d}4<M,\qquad
 f_{N,d}(d-1)=\binom{d-1}{2}+\frac k2<M
\]
by \(N\leq2d-1\) and \(k\leq d-1\). This contradicts the lemma.

If \(a<0\), put \(r=d-k\geq1\). Now \(a=r-k/2\), so \(k\geq2r+1\) and \(a+1/2\leq0\). The latter inequality puts the projected endpoint in \eqref{eq:minfloor} at or below \(M\). Substitution gives
\[
 N=2k+r,\quad m=V(d-1,k-1)=(k-1)(2r+1)+\binom r2,\quad p=2r+1 .
\]
Use \(u=p-1=2r\) in Lemma~\ref{lem:minest}. Direct subtraction gives
\[
\begin{aligned}
 m-f_{N,p}(p/2)&=(2k-r-2)(2r+1)/4+\binom r2,\\
 m-f_{N,p}(2r)&=(4kr-3r^2-2r-1)/2 .
\end{aligned}
\]
Both are positive. In the first line \(2k-r-2\geq3r\), and in the second the numerator is at least \(5r^2+2r-1\). This is again a contradiction.

\subsection{Forcing a clique when \texorpdfstring{\(a\geq1/2\)}{a is positive}}
The two cases exhaust the possibilities since \(2a\) is integral. Take \(N=d+i\) with \(1\leq i\leq k\) and suppose
\begin{equation}\label{eq:minbudget}
 E\leq F(d,k)-1\leq D_d+k-2=M+d+k-2<M+2d-3 .
\end{equation}
We prove the stronger assertion. If \(i=1\) we have a simplex, so assume \(i\geq2\).

This time \((d-1)-3(k-1)/2=a+1/2\geq1\). Hence \(F(d-1,k-1)=M+k-2\) by \eqref{eq:switch}. In particular every projection with at most \((d-1)+(k-1)\) vertices has at least \(M\) strict pairs by \eqref{eq:minfloor}. Furthermore, if
\begin{equation}\label{eq:mintrigger}
 |Y|\leq(d-1)+(k-1),\qquad \sa(Y)\leq M+k-3 ,
\end{equation}
the stronger assertion in dimension \(d-1\) at parameter \(k-1\) gives a \(d\)-clique in \(Y\) when \(k\geq3\). When \(k=2\) the projected polytope would be a simplex with at most \(M-1\) pairs, which is impossible. Thus whenever \eqref{eq:mintrigger} holds we have either an immediate contradiction or, by Lemma~\ref{lem:minlift}, a \(d\)-clique in \(X\) avoiding the marks.

If \(x\) is universal, \eqref{eq:minuniversal} rules out \(i=k\). For \(i<k\), projecting at \(x\) gives \(|Y|\leq d+i-1\leq(d-1)+(k-1)\) and
\[
 \sa(Y)\leq E-(d+i-1)\leq M+k-i-1\leq M+k-3 .
\]
By \eqref{eq:mintrigger} we can add \(x\) to the lifted clique, proving the assertion.

Assume henceforth that no vertex is universal. If a nonedge \(xz\) has degree sum at least \(d+2\), mark both ends. By \eqref{eq:mindouble} and \eqref{eq:minbudget},
\[
 |Y|\leq d+i-2,\qquad
 \sa(Y)\leq E-(d+2)+1\leq M+k-3 .
\]
By \eqref{eq:mintrigger} a \(d\)-clique avoids the ends of each such nonedge. Hence if there is even one such nonedge, Lemma~\ref{lem:minhigh} gives a \((d+1)\)-clique.

It remains to consider graphs in which every nonedge has degree sum at most \(d+1\). Take a vertex of maximum degree and one of its non-neighbours. Since the latter has a partner, \(\Delta\leq d\). Projecting at this nonedge gives \(\sa(Y)\geq M\), and hence \(E\geq M+\Delta\) by \eqref{eq:minsingle}. If \(\Delta\leq d-1\), apply Lemma~\ref{lem:minest} with \(p=d+1\), \(m=M\), \(u=d-1\). Its two endpoint values satisfy
\[
 \frac{(N-2)(d+1)}4\leq M-1,\qquad
 \binom{d-1}{2}+i\leq M-1 ,
\]
since \(i\leq k\leq d-2\). This is impossible.

Finally let \(\Delta=d\) and let \(S\) be the closed neighbourhood of a vertex of degree \(d\). Each of the \(i-1\) vertices outside \(S\) has degree at most one. If some \(u,v\in S\) are nonadjacent, at most \(d+1\) edges inside \(S\) meet them. Counting all other edges inside \(S\) on its \(d-1\) remaining vertices gives
\[
 E\leq\binom{d-1}{2}+(d+1)+(i-1)\leq D_d-1 .
\]
But \(E\geq M+d=D_d\). Consequently \(S\) is a clique of order \(d+1\). This proves the stronger assertion and completes the induction. The constructions of Section~\ref{sec:minexamples} and identity \eqref{eq:difference} now prove Theorem~\ref{thm:minimum}.

\subsection{If nonvertices are allowed}
We can now quantify the effect of allowing nonvertices. For \(d+1\leq n=d+k\leq2d\), the minimum strict count among affinely spanning sets of \(n\) sites, even if all must lie on the boundary, is
\[
 \min_{1\leq j\leq k} F(d,j)=\min\{D_d,V(d,k)\}.
\]
Indeed the hull has \(d+j\) vertices for some \(1\leq j\leq k\). Its strict count is unchanged by adding nonvertices, by \eqref{eq:difference}. The concavity argument of \eqref{eq:minfloor} gives the displayed lower bound, and either endpoint can be realised by adding any needed sites on an edge. For \(n\geq2d\) the spanning minimum is \(d\). The full-dimensional, centrally symmetric difference body has at least \(2d\) vertices, since the representatives of opposite vertex pairs must span, and a cross-polytope with extra sites on its edges attains the bound. For example, at seven sites in dimension three the spanning minimum is three, whereas requiring seven vertices gives six.

\section{Formalisation in Lean 4}\label{sec:lean}
Two standalone projects formalise the extremal statements. Both use real coordinates and finite sets of distinct points. In both, the predicate \texttt{Poly} requires full affine span and equality of the input set with the extreme points of its convex hull. Table~\ref{tab:lean} gives the scope of the two projects. The module counts include the respective library entry points.

\begin{table}[htbp]
\caption{Extremal statements with attainment in Lean~4. The last two columns count replayed modules and audited declarations.}\label{tab:lean}
\begin{tabular}{@{}l l rr@{}}
\hline
Project & Domain and extremum & Modules & Audited\\
\hline
\texttt{ThreeDimensionalMaxima} & \(\R^3\), pair maxima & 142 & 172\\
 & and difference-body maximum & & \\
\texttt{StrictMinimum} & \(d\geq2,\ d+1\leq n\leq2d\), & 24 & 183\\
 & strict and difference-body minima & &\\
\hline
\end{tabular}
\end{table}

\subsection{Three-dimensional maxima}
In the namespace \texttt{ExactCounts.Real3}, the theorem \texttt{counts\_exact} gives three greatest-element statements for \(n\geq4\). The first ranges over arbitrary finite sets for ordinary pairs. The other two range over polytope vertex sets for strict pairs and the difference body. The formalisation identifies the extreme points of \(P+(-P)\) among the ordered differences and proves the counting identity. The theorems \texttt{ordinary\_exact} and \texttt{strict\_exact\_all} include the smaller point sets. The theorem \texttt{ordinary\_exact\_spanning} imposes full affine span. The boundary assertion follows directly from the cube construction.

The formal proof uses the same local geometric exclusions as the article. In the strict graph count it uses ordered configurations and integer bounds for the contributions, scaled by twelve. In the ordinary facet count it proves the needed incidence inequalities directly from supporting functionals. The inverse and family statements of Section~\ref{sec:construction} are deductions in the text.

\subsection{The strict minimum}
In the namespace \texttt{Minimum}, the theorem \texttt{contact\_iff} expresses strict adjacency by unique opposite supports on the entire convex hull. The theorem \texttt{unordered\_count} identifies the count with the cardinality of the finite set of unordered pairs. Each pair has exactly two orientations. The statements \texttt{strict\_minimum} and \texttt{unordered\_minimum} give the least realised count in these two formulations. The theorem \texttt{body\_identity} proves \eqref{eq:difference}, and \texttt{difference\_minimum} gives the corresponding least number of extreme points of the actual difference body. The theorem \texttt{range\_in\_III} states the result for \(d+2\leq n\leq2d-2\).

The theorem \texttt{attainable} constructs a vertex set with the asserted count. In Lean each example needs only an upper bound, since the universal lower bound forces equality for whichever construction has the smaller count. Section~\ref{sec:minexamples} computes both counts directly. The earlier results for \(n>2d\) and the deductions with extra nonvertices are outside this minimum formalisation.

\subsection{Counting by rank in the formal proof}
The formal proof of Lemma~\ref{lem:minconnected} uses the same first contact and simultaneous ties, then counts dimensions in place of quotient lines. We give the correspondence since it explains why the formal proof can keep all projections in fixed ambient coordinates.

Represent a point by \(\widehat x=(x,1)\) and a set \(D\) by the linear span \(H_D\) of its lifted points. Write \(\pi\) now for the linear quotient by \(H_C\), so \(\dim\pi(H_X)=q=d-r\). Each outside vertex \(b\) supplies a linear map
\[
 A_b(f)=f(\widehat b)\pi(\widehat b)
\]
on the dual space. Let \(T\) be the span of these maps and \(T_D\) the subspace of \(T\) vanishing on all forms annihilating \(H_D\). As the visited set \(D\subseteq C\) grows, so does \(T_D\).

Suppose the next tree edge has \(x\in D\) and \(\widehat y\notin H_D\). For the ties in the lemma put \(\rho=G_0(c)/G_0(b)\ne0\). Then \(\widehat c-\widehat y=\rho(\widehat b-\widehat x)\), so
\[
 (A_c-\rho^2 A_b)(f)=\rho f(\widehat y-\rho\widehat x)\pi(\widehat b).
\]
This map belongs to \(T_{D\cup\{y\}}\). Evaluate at a fixed form \(f\) vanishing on \(H_D\) with \(f(\widehat y)\ne0\). Evaluation kills \(T_D\), while the displayed values span \(\pi(H_X)\) by the first-contact argument for all quotient directions. Thus the dimension increases by at least \(q\). The \(r\) retained edges give at least \(rq\) dimensions. Finally choose a form vanishing on \(H_C\) and nonzero on each \(\widehat b\) outside \(H_C\). Evaluation there kills \(T_C\) and maps \(T\) onto \(\pi(H_X)\), giving another \(q\) dimensions. Hence \(|X\setminus C|\geq\dim T\geq(r+1)q\), as in the written proof.

\subsection{Verification}
The two projects pin Lean~4.34.1 and the same Mathlib revision. Each verification script compiles the project, checks the axiom dependencies of its audited declarations and invokes \texttt{leanchecker}. Separate clean builds of the maxima project produced matching reports, and the minimum project was also replayed from a fresh extraction. The reported dependencies in both audits are confined to propositional extensionality, classical choice and quotient soundness.

\section{Concluding Remarks}
In three dimensions the ordinary and strict maxima have different leading terms. The balanced cube-edge construction uses nonvertex boundary sites, while strict witnesses give the exact three-arc count with its linear correction and the separate exception at six points. The inverse formulas give the least sizes for prescribed counts. The exact finite bounds exclude five ordinary classes of size at least three and four strict classes of size at least two. Together with the constructions this gives four and three respectively as the largest numbers of arbitrarily large classes.

For the strict minimum, prescribing vertices is what makes projection useful. A pair that fails to admit unique opposite supports permits a common displacement, so both degrees enter the projected count. Connectivity then determines the cost of the vertices outside a clique. At \(2d\) vertices connectivity can fail and the minimum falls from \(3(d-1)\) to \(d\). In terms of difference bodies the corresponding counts are \(6(d-1)\) and \(2d\).

Thus the same identity \eqref{eq:difference} converts the three-dimensional strict maximum and the strict minimum in every dimension into sharp statements about polytopes. The unrestricted maximum problems in higher dimensions remain separate. Other questions left open here include the ordinary maximum restricted to vertex sets in all orders, a classification of all extremisers and the determination of all attainable intermediate counts.

\backmattersection{Competing interests}
\nocompetinginterests

\backmattersection{Funding}
\nofunding

\backmattersection{Data and code availability}
The accompanying support archive contains both Lean projects, dependency manifests, verification scripts and replay instructions. Sections~\ref{sec:construction} and~\ref{sec:minexamples} give explicit constructions. The original article and its three-dimensional formalisation are available at \href{https://doi.org/10.5281/zenodo.25641834}{\mbox{10.5281/zenodo.25641834}}. The concept DOI \href{https://doi.org/10.5281/zenodo.25641833}{\mbox{10.5281/zenodo.25641833}} identifies the version family. 

\backmattersection{Use of AI tools}
The author used agentic AI tools developed by OpenAI and Anthropic to carry out their research strategy and assist with proof development, Lean formalisation and manuscript preparation. The author takes full responsibility for the content.

\end{document}